\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Convex surfaces in de Sitter space with prescribed metric},pdfauthor={Tejasvi Singh Tomar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{corollaryD}{Corollary D}
\newtheorem*{theoremAp}{Theorem A$'$}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\dS}{\mathrm{dS}}
\newcommand{\sys}{\mathrm{sys}}
\newcommand{\diam}{\mathrm{diam}}
\newcommand{\Haus}{\mathcal{H}^2}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\conv}{conv}

\title{Convex surfaces in de Sitter space with prescribed metric}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
We prove that every CAT(1) metric on the $2$-sphere whose closed geodesics all have length greater than $2\pi$ is the dual metric of a compact convex body in hyperbolic $3$-space; equivalently, it is the induced metric of a convex spacelike sphere in de Sitter space. This statement was announced without a published proof by G.~Moussong in 1999. We also prove the analogue in higher genus: a length metric of curvature at most $1$ on a closed orientable surface without contractible closed geodesics of length at most $2\pi$ is the induced metric of a convex spacelike Fuchsian surface in de Sitter space if the genus is at least two, and the Gauss image of a hyperbolic cusp with convex boundary if the surface is a torus. No regularity is assumed. Together with the known cases of curvature bounded by $0$ and $-1$, this proves a conjecture of Labeni on the realization of metrics with curvature bounded above in Lorentzian $3$-manifolds of constant curvature. The main new step is a compactness statement, proved through a rim theorem for convex sets with a single ideal point. In an appendix we prove the form of a smoothing theorem for CAT(1) surfaces with control of area that we use.
\end{abstract}

\maketitle

\section{Introduction}

Let $K\subset\Hy^3$ be a compact convex body. Its \emph{dual metric} is the intrinsic metric on the set of its supporting planes, viewed as points of de Sitter space $\dS^3$; for smooth strictly convex $K$ it is the third fundamental form of $\partial K$. Hodgson and Rivin~\cite{HR93} characterized the dual metrics of compact convex polyhedra: they are the spherical cone metrics on $S^2$ with cone angles greater than $2\pi$ whose closed geodesics have length greater than $2\pi$. Schlenker~\cite{Schlenker96,Schlenker06} proved the smooth analogue: a smooth metric on $S^2$ with curvature $K<1$ whose closed geodesics have length greater than $2\pi$ is the third fundamental form of a smooth strictly convex body in $\Hy^3$. Both results include uniqueness.

For metrics without regularity, the natural class is that of CAT(1) metrics. Labeni conjectured~\cite[Conjecture~1.2.5]{Labeni20} that a closed orientable surface with a metric of curvature at most $k$ in the sense of Alexandrov, without contractible closed geodesics of length at most $2\pi$, admits a convex isometric embedding into a $3$-dimensional Lorentzian manifold of constant curvature $k$; by scaling, $k\in\{-1,0,1\}$, and the condition on closed geodesics matters only for $k=1$. The target manifolds are quotients of domains: of the future cone in Minkowski space for $k=0$ (or $\R^{2,1}/\mathbb Z^2$ for the flat torus), and of open domains of anti-de Sitter or de Sitter space for $k=-1$ or $k=1$. By Gauss--Bonnet, the cases are: for $k=-1$ only genus $g\ge2$; for $k=0$ the flat torus, which is trivial, and $g\ge2$; for $k=1$ every genus. For the sphere and $k=+1$ the statement is~\cite[Theorem~4.2.3]{Labeni20}, with a sketch of proof by polyhedral approximation (\S4.2.4) that the thesis leaves incomplete for $k=1$ (\S1.3); the case of higher genus is~\cite[Theorem~4.2.5]{Labeni20}, also sketched. The case $k=0$ is due to Fillastre and Slutskiy~\cite{FS18} (the flat torus being trivial) and the case $k=-1$ to Labeni~\cite{Labeni22}. The case of positive $k$ is posed as open in~\cite[\S1]{Labeni22}; see also~\cite[\S1]{Prosanov25}. Theorems~A and~A$'$ below prove the case $k=+1$ in all genera, and hence the conjecture.

\begin{theoremA}
Let $d$ be a CAT(1) metric on $S^2$ all of whose closed geodesics have length greater than $2\pi$. Then there is a compact convex body $K\subset\Hy^3$ with nonempty interior whose dual metric is isometric to $(S^2,d)$. Equivalently, $(S^2,d)$ is isometric to the induced intrinsic metric of a convex spacelike sphere in $\dS^3$.
\end{theoremA}

After stating the theorem of Hodgson and Rivin and recalling Schlenker's smooth analogue, Davis and Moussong~\cite[\S7.4]{DM99} write: ``This theorem has recently been extended to general length metrics on the 2-sphere by the second author by using Rivin's Theorem and ideas of Aleksandrov.'' The announcement is repeated in~\cite[\S1]{Schlenker01} and in the final section of~\cite{Schlenker06}. We know of no written proof. Theorem~A gives one for the existence part.

A metric on $S^2$ of curvature at most $1$ in the sense of Alexandrov is locally CAT(1), and a compact locally CAT(1) space whose closed geodesics have length at least $2\pi$ is CAT(1)~\cite[\S3]{Bowditch95}. So the hypotheses of~\cite[Theorem~4.2.3]{Labeni20} imply those of Theorem~A. The hypothesis cannot be weakened to closed geodesics of length at least $2\pi$. For instance the round sphere is not the dual metric of a convex body with nonempty interior: such a dual sphere has area $4\pi+\mathrm{area}(\partial K)>4\pi$, by the Gauss--Bonnet formula for the third fundamental form and approximation (Lemma~\ref{lem:H1}). Points, segments and planar convex sets have dual metrics with systole exactly $2\pi$ (\S\ref{sec:lowdim}). We know of no written proof that $\sys(\delta_K)>2\pi$ for every convex body $K$ with nonempty interior. For polyhedra and for smooth strictly convex bodies this is part of~\cite{HR93,Schlenker96}; in general it is part of the announcement as stated in~\cite[\S1]{Schlenker01}, and of the extension of~\cite[Theorem~7.3.1]{DM99} announced in~\cite[\S7.3]{DM99}.

\begin{theoremAp}
Let $S$ be a closed orientable surface of genus $g\ge1$ and $d$ a length metric on $S$ of curvature at most $1$ in the sense of Alexandrov, without contractible closed geodesics of length at most $2\pi$. If $g\ge2$, then $(S,d)$ is isometric to the quotient of a convex spacelike surface in $\dS^3$ invariant under a cocompact Fuchsian group (Theorem~\ref{thm:genus2}). If $g=1$, then $(S,d)$ is the Gauss image of a hyperbolic cusp with convex boundary, i.e.\ the quotient of a convex spacelike surface in $\dS^3$ invariant under a parabolic action of $\mathbb Z^2$ (Theorem~\ref{thm:torus}).
\end{theoremAp}

The smooth case of Theorem~A$'$ for $g\ge2$ is due to Labourie and Schlenker~\cite{LS00} (see also~\cite[Theorem~1.2.3]{Labeni20}); for polyhedral metrics, Theorem~A$'$ is due to Schlenker~\cite{Schlenker01} and Fillastre~\cite{Fillastre11} ($g\ge2$) and to Fillastre and Izmestiev~\cite{FI11} ($g=1$). For the torus, even the smooth case is posed as open in~\cite[Table~1.2]{Labeni20}. Theorems~A and~A$'$ give convex, possibly non-smooth, realizations; we do not address their regularity or uniqueness.

The proof follows a familiar scheme. A CAT(1) metric is approximated by smooth metrics with curvature less than~$1$ and closed geodesics longer than $2\pi$; Schlenker's theorem realizes these by convex bodies $K_n$; one then shows that the $K_n$ subconverge and that the dual metric of the limit is $d$. The two difficulties are that the $K_n$ might escape to infinity, and that dual metrics are only upper semicontinuous under Hausdorff convergence. The first is the heart of the paper.

\begin{theoremB}[Escape Lemma]
Let $K_n\subset\Hy^3$ be smooth strictly convex bodies, and let $d_n$ be metrics on $S^2$ isometric to their dual metrics. Suppose that $d_n\to d$ uniformly, where $d$ is CAT(1) with $\sys(d)>2\pi$, and that $\limsup_n|A|_{d_n}\le|A|_d$ for every closed $A\subset S^2$. Then the diameters of the $K_n$ are bounded.
\end{theoremB}

Here a closed geodesic is a closed curve that is locally length-minimizing, $\sys(d)$ is the length of a shortest one, and $|\cdot|$ denotes two-dimensional Hausdorff measure. The key tool is a description of the dual metric near an ideal point. Normalize a long body $K_n$ so that one endpoint of a diameter is fixed and the other tends to the point $\infty$ of the upper half-space model. The limit is a closed convex set $G$ with a single ideal point, containing the vertical ray above each of its points. Its supporting planes not through $\infty$ are hemispheres, and assigning to such a plane the centre $c\in\R^2$ of the hemisphere identifies the finite part of the dual of $G$ with the whole plane $\R^2$ (\S\ref{sec:dome}).

\begin{theoremC}[Rim Theorem]
Let $G\subset\Hy^3$ be a closed convex set whose only ideal point is $\infty$, which contains the vertical ray above each of its points, and which has finite boundary area (in the sense of Lemma~\ref{lem:areaB}). Then the metric completion of the finite part of its dual is a closed disc, and its boundary circle, with the induced metric, is isometric to a circle of length $2\pi$.
\end{theoremC}

For polyhedral surfaces, the corresponding statement is due to Schlenker~\cite[Proposition~4.20]{Schlenker01}: if finitely many vertices converge to one ideal point while the others do not, the limit metric has a closed geodesic of length $2\pi$. See also~\cite{HR93} and~\cite[Lemma~5.6]{Fillastre11}.

The proof of Theorem~C caps $G$ at a finite point far above and applies a hemisphere argument in the dual of the capped body, which is CAT(1) (Lemma~\ref{lem:I1}). Given Theorem~C, the Escape Lemma follows from an annulus argument: the duals of the two ends of a long body embed as disjoint caps in $(S^2,d)$, and a shortest curve separating them is a closed geodesic of length $2\pi$, which is excluded. The identification of the limit, when the bodies stay bounded, uses equality of areas together with a rigidity lemma for surfaces of bounded curvature (Lemma~\ref{lem:rigidity}), based on Reshetnyak's isothermal coordinates.

The smoothing input is a theorem of Chowdhury, Hu, Romney and Tsou~\cite[Theorem~1.4]{CHRT25}; Appendix~\ref{app:smoothing} proves the version we need, including an area inequality, for CAT(1) spheres (Proposition~\ref{prop:smoothing}), using two theorems of Alexandrov and Zalgaller~\cite{AZ62}.

As an application (\S\ref{sec:application}) we obtain:

\begin{corollaryD}
Let $S=(S^2,d)$ be CAT(1) with $\sys(d)>2\pi$. Then the Euclidean cone over $S$ is the asymptotic cone of a Hadamard $3$-manifold, namely of a smooth convex spacelike hypersurface of Minkowski space.
\end{corollaryD}

For $\sys>2\pi$ this removes a limiting argument from the proof in~\cite[\S6.10]{PaperIII} that the Izeki--Nayatani invariant vanishes for CAT(1) $2$-spheres.

\subsection*{Organization}
Section~\ref{sec:prelim} collects preliminaries. Section~\ref{sec:I1} shows that dual metrics of compact convex bodies are CAT(1). Section~\ref{sec:dome} introduces the dome chart. Section~\ref{sec:rim} proves Theorem~C. Section~\ref{sec:tools} contains the convergence and rigidity lemmas, Section~\ref{sec:escape} proves Theorem~B and, in \S\ref{sec:general}, states its ingredients for group actions, and Section~\ref{sec:proofA} proves Theorem~A. Sections~\ref{sec:genus2} and~\ref{sec:torus} prove Theorem~A$'$ for genus at least two and for the torus. Section~\ref{sec:application} gives Corollary~D. Appendix~\ref{app:smoothing} proves the smoothing proposition.

\section{Preliminaries}\label{sec:prelim}

\subsection{CAT(1) spaces and cones}
We use~\cite{AKP} for CAT($\kappa$) spaces; item numbers refer to arXiv:1903.08539v6. A metric $d$ on $S^2$ is \emph{CAT(1)} if it is a length metric and $(S^2,d)$ is a CAT(1) space. In a CAT(1) space:
\begin{itemize}[leftmargin=*]
\item geodesics of length $<\pi$ are unique and depend continuously on their endpoints~\cite[9.8, 9.13]{AKP};
\item local geodesics of length $<\pi$ are geodesics~\cite[9.22]{AKP}; in particular a closed local geodesic (a closed curve that is locally length-minimizing) has length at least $2\pi$, since otherwise its two halves would be distinct geodesics of length $<\pi$ with the same endpoints;
\item balls of radius $<\pi/2$ are convex and contractible~\cite[9.27, 9.13]{AKP};
\item Alexandrov angles exist and are bounded by the comparison angles, for triangles of perimeter $<2\pi$~\cite[\S9]{AKP}.
\end{itemize}
For a metric space $(Y,d_Y)$ we write $C(Y)$ for the Euclidean cone over $Y$, with the metric given by the cosine rule applied to $\min(d_Y,\pi)$~\cite[\S11.A--C]{AKP}. By Berestovskii's theorem~\cite[11.7(a)]{AKP}, $C(Y)$ is CAT(0) if and only if $Y$ is CAT(1). A geodesic space is CAT(0) if and only if every quadruple of points satisfies the CAT(0) four-point condition~\cite[Definition~9.3, 9.14, 9.21]{AKP}; this condition is preserved under pointwise limits of metrics, directly from the definition (cf.~\cite[9.7]{AKP}).

For a CAT(1) metric $d$, \emph{all closed geodesics have length $>2\pi$} is equivalent to $\sys(d)>2\pi$. Indeed, closed local geodesics of bounded length are uniformly Lipschitz and their subarcs of length $<\pi$ are geodesics, so a minimizing sequence converges (Arzel\`a--Ascoli) to a closed local geodesic, whose length is at least $2\pi$.

\subsection{Surfaces of bounded curvature}
A CAT(1) metric on $S^2$ has bounded curvature in the sense of Alexandrov and has no cusp points~\cite[Theorems~1.1 and~1.5]{CHRT25}; these theorems are stated for arbitrary CAT($\kappa$) surfaces and for closed length surfaces respectively, so they also hold for closed surfaces of curvature at most $1$. We use the theory of such surfaces from~\cite{AZ62} and~\cite{Res93}, as presented in~\cite{Fillastre,Troyanov}. The curvature $\omega$ is a finite signed Borel measure; Hausdorff area $\Haus$ agrees with Alexandrov's area~\cite[p.~214]{AZ62}; see also~\cite{Marot}. By Corollary~\ref{cor:omegaplus}, $\omega^+\le\Haus$ for every metric that is locally isometric to an open subset of a CAT(1) sphere.

\subsection{Polar duality}\label{sec:polar}
Let $\R^{3,1}$ carry the form $\langle x,y\rangle=-x_0y_0+\bar x\cdot\bar y$, with $\Hy^3=\{\langle x,x\rangle=-1,\ x_0>0\}$ and $\dS^3=\{\langle x,x\rangle=1\}$. For a compact convex set $K\subset\Hy^3$ let $\hat K=\{\bar x/x_0:x\in K\}$ be its Klein image in the unit ball, let $c(K)=\max_{\hat K}|p|<1$, and let $U=h_{\hat K}$ be the Euclidean support function of $\hat K$. Then $U$ is convex, $1$-homogeneous and $c(K)$-Lipschitz, and the polar cone $\{y:\langle y,x\rangle\le0\ \forall x\in K\}$ has boundary $\Gamma_U=\mathrm{graph}(U)$. The \emph{dual sphere} is $K^*=\Gamma_U\cap\dS^3$, the set of outward unit normals of supporting planes, and the \emph{dual metric} $\delta_K$ is the induced length metric on $K^*$. For a Lipschitz curve $\gamma$ in $\R^3$, the induced length of its lift to $\Gamma_U$ is
\[
L_U(\gamma)=\int\sqrt{|\gamma'|^2-((U\circ\gamma)')^2}\,dt,
\]
and the corresponding length metric $d_U$ on $\R^3$ satisfies $\sqrt{1-c^2}\,|\cdot|\le d_U\le|\cdot|$. Since $\Gamma_U$ is a cone over $K^*$ whose generators $t\nu$, $\nu\in K^*$, satisfy $\langle\nu,\nu\rangle=1$ and $\langle\nu,\nu'\rangle=0$, the length element is $dt^2+t^2|\nu'|^2$, and $(\R^3,d_U)$ is isometric to $C(K^*,\delta_K)$: a Lipschitz curve off the apex is $t\nu$ with $t,\nu$ Lipschitz, which gives one inequality, and unrolling a $\delta_K$-near-minimizer into the plane, or passing through the apex, gives the other. For smooth strictly convex $K$, $\delta_K$ is the third fundamental form of $\partial K$.

\subsection{Bodies with empty interior}\label{sec:lowdim}
If $K$ is a point or a segment, $\delta_K$ is the round metric. If $K=F$ is a compact convex set spanning a plane $P=n^\perp$, then $K^*$ is the union of the meridians $\cos\varphi\, m+\sin\varphi\, n$, $|\varphi|\le\pi/2$, over the dual points $m$ of the supporting lines of $F$ in $P$; the metric is $d\varphi^2+\cos^2\varphi\,d\psi^2$, where $\psi$ is the turning parameter, of total length $2\pi+\mathrm{area}(F)$ by the Gauss--Bonnet formula in $\Hy^2$. Thus $\delta_F$ is the spherical suspension of a circle of length $2\pi+\mathrm{area}(F)\ge2\pi$, and two meridians at angle $\pi$ form a closed geodesic of length $2\pi$. In all three cases $\sys(\delta_K)=2\pi$.

\section{Dual metrics are CAT(1)}\label{sec:I1}

\begin{lemma}\label{lem:I1}
For every compact convex $K\subset\Hy^3$, possibly with empty interior, $(K^*,\delta_K)$ is CAT(1).
\end{lemma}

For compact polyhedra this follows from~\cite{HR93}, and for convex polyhedral sets in all dimensions it is due to Charney and Davis~\cite{CD95}. The general case was announced in~\cite[\S7.3]{DM99}, and Milka~\cite[Theorem~10]{Milka85} announced the local bound, curvature at most~$1$. The proof below carries out the approximation argument sketched at the end of~\cite{CDM97}.

\begin{proof}
Let $\rho_\eps$ be a standard mollifier supported in $B(0,\eps)$ and $U_\lambda=U*\rho_{1/\lambda}$. Then $U_\lambda$ is smooth and convex with $|\nabla U_\lambda|\le c$, so $\mathrm{graph}(U_\lambda)$ is a smooth spacelike hypersurface with nonnegative second fundamental form with respect to the future timelike normal. By the Gauss equation its sectional curvatures are $-\det(\mathrm{II}|_\Pi)\le0$, its induced metric is at least $(1-c^2)|dx|^2$ and hence complete, and it is diffeomorphic to $\R^3$. Hence $(\R^3,d_{U_\lambda})$ is locally CAT(0)~\cite[II.1A.6]{BH} and, by the Cartan--Hadamard theorem~\cite[9.65]{AKP}, CAT(0).

We claim that $d_{U_\lambda}\to d_U$ uniformly on compact sets. The integrand $p\mapsto\sqrt{|v|^2-(p\cdot v)^2}$ is concave, so Jensen's inequality and Fubini's theorem give $L_{U_\lambda}(\gamma)\ge\int L_U(\gamma-y)\rho_{1/\lambda}(y)\,dy\ge d_U(\gamma(0),\gamma(1))-2/\lambda$, whence $d_{U_\lambda}\ge d_U-2/\lambda$. Conversely, fix a Lipschitz curve $\gamma$ with $L_U(\gamma)\le d_U(x,y)+\eps$. Since $|U_\lambda-U|\le c/\lambda$ and $|(U_\lambda\circ\gamma)'|\le c|\gamma'|$, we have $(U_\lambda\circ\gamma)'\to(U\circ\gamma)'$ weakly-$*$ in $L^\infty$. The functional $v\mapsto\int\sqrt{|\gamma'|^2-v^2}\,dt$ has a concave continuous integrand and is therefore weakly-$*$ upper semicontinuous, so $\limsup_\lambda L_{U_\lambda}(\gamma)\le L_U(\gamma)$. As the metrics are uniformly bi-Lipschitz to the Euclidean one, the convergence is uniform on compact sets.

The space $(\R^3,d_U)$ is a proper length space, hence geodesic~\cite[2.14--2.15]{AKP}, and it satisfies the four-point condition as a pointwise limit of CAT(0) metrics. So it is CAT(0), and $(K^*,\delta_K)$ is CAT(1) by Berestovskii's theorem.
\end{proof}

\section{The dome chart}\label{sec:dome}

We use the upper half-space model $\{(x,t):x\in\R^2,\ t>0\}$ and put $z=\infty$. An oriented plane not through $\infty$ is a hemisphere $\partial D(c,\rho)$, where $D(c,\rho)=\{|x-c|^2+t^2<\rho^2\}$. Its unit normal in $\R^{3,1}$ is $\nu(c,\rho)=(1+|c|^2-\rho^2,\,2c,\,|c|^2-\rho^2-1)/(2\rho)$, and the de Sitter metric on such planes is
\[
g_{\dS}=\frac{|dc|^2-d\rho^2}{\rho^2}.
\]
We call $(c,\rho)$ the \emph{dome chart}. The name refers to these hemispheres; the chart is unrelated to the dome of a planar domain in the sense of Epstein and Marden~\cite{EM87}. Vertical planes form the null boundary, on which the induced metric degenerates to $d\theta^2$, $\theta$ being the direction of the normal. Closed half-balls $\overline{D}(c,\rho)$ and complements of open half-balls are hyperbolic half-spaces. Consequently, for $K=\conv(S)$,
\begin{equation}\label{eq:hull}
\rho_K(c):=\mathrm{dist}_E((c,0),K)=\inf_{y\in S}|(c,0)-y|,\qquad R_K(c):=\sup_{y\in S}|(c,0)-y|.
\end{equation}

\begin{definition}
The \emph{lower chart} of a closed convex set $K$ is $c\mapsto\partial D(c,\rho_K(c))$: the supporting planes with $K$ outside the hemisphere and $\infty$ on the side of $K$. For compact $K$ the \emph{upper chart} is $c\mapsto\partial D(c,R_K(c))$, with the opposite orientation. The chart metric on the lower chart is
\[
d_{L_K}(c,c')=\inf_\gamma\int\frac{\sqrt{|\gamma'|^2-((\rho_K\circ\gamma)')^2}}{\rho_K(\gamma)}\,dt,
\]
the infimum over Lipschitz curves from $c$ to $c'$, and similarly with $R_K$.
\end{definition}

For compact $K$ the dual sphere is the union of the lower chart $L_K$, the upper chart $U_K$, and the circle $C_K$ of vertical supporting planes; the lower chart at azimuth $\theta$ and the upper chart at azimuth $\theta+\pi$ both tend to the vertical supporting plane with outward normal $u_\theta=(\cos\theta,\sin\theta)$.

\begin{lemma}\label{lem:dome}
Let $K$ be closed and convex, and let $c\in\R^2$ be such that every nearest point of $K$ to $(c,0)$ has height at least $t_{\min}>0$ (for instance $K\subset\{t\ge t_{\min}\}$).
\begin{enumerate}[label=(\alph*)]
\item $\rho_K$ is $1$-Lipschitz, semiconcave and differentiable almost everywhere, and $\rho_K^2-|c|^2=\inf_{y\in K}(-2c\cdot x_y+|x_y|^2+t_y^2)$ is concave.
\item Every supergradient of $\rho_K$ at $c$ satisfies $|\nabla\rho_K|^2\le1-(t_{\min}/\rho_K(c))^2$; at a point of differentiability with nearest point $(x_\pi,t_\pi)$, $\nabla\rho_K=(c-x_\pi)/\rho_K$.
\item The area element of the chart metric is $\sqrt{1-|\nabla\rho_K|^2}\,\rho_K^{-2}\,dc$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\rho_K$ is a distance function, hence $1$-Lipschitz, and the formula writes $\rho_K^2-|c|^2$ as an infimum of affine functions of $c$; so $\rho_K^2$, and with it $\rho_K$, is semiconcave, and Rademacher's theorem gives differentiability almost everywhere. (b) follows from~\eqref{eq:hull}, since supergradients are convex combinations of reachable gradients. For (c), at every point of differentiability of $\rho_K$ the identity map $(\R^2,|\cdot|)\to(\R^2,d_{L_K})$ has metric differential $v\mapsto\sqrt{|v|^2-(\nabla\rho_K\cdot v)^2}/\rho_K$ in the sense of Kirchheim~\cite{Kirchheim94}. The upper bound follows from straight segments. For the lower bound, near-minimizers between points at distance $r$ stay within $O(r)$ of them by the uniform spacelikeness (b), and there supergradients are $o(1)$-close to the gradient~\cite[Theorem~24.5]{Rockafellar}. Kirchheim's area formula~\cite{Kirchheim94} gives (c).
\end{proof}

Ridges and cone points occur: for the hull of two balls and $\infty$, $\rho_K$ is the minimum of two smooth functions; a face of $K$ produces a cone point of angle $2\pi$ plus the area of the face.

\section{Convex sets with one ideal point: the Rim Theorem}\label{sec:rim}

\subsection{Hypotheses}
We consider sets $G$ satisfying:
\begin{enumerate}[label=(G\arabic*)]
\item\label{G1} $G$ is a nonempty closed convex subset of $\Hy^3$, and $G+\{0\}\times[0,\infty)\subset G$;
\item\label{G2} the closure of $G$ in the compactified ball meets the sphere at infinity only in $\infty$, and $(0,t_0)\in G$ (this can always be arranged by a horizontal translation);
\item\label{G3} $s(t):=\sup\{|x|:(x,\tau)\in G,\ \tau\le t\}<\infty$ for all $t$, and $\int^\infty s(t)\,t^{-2}\,dt<\infty$.
\end{enumerate}
Let $X_\tau=\{x:(x,\tau)\in G\}$; by~\ref{G1} it is the vertical projection of $G\cap\{t\le\tau\}$.

\begin{lemma}\label{lem:areaB}
If $G$ satisfies~\ref{G1}--\ref{G2} and has finite boundary area, then~\ref{G3} holds. Here boundary area means $\mathrm{area}(\partial G)$ if $G$ has nonempty interior, and $2\Haus(G)$ if $G$ lies in a vertical plane; for a vertical ray, $s\equiv0$.
\end{lemma}

\begin{proof}
Suppose $G$ has interior. For $x\in X_\tau$ the vertical line through $x$ meets $G$ in a ray $[g(x),\infty)$ with $g(x)\le\tau$ and $(x,g(x))\in\partial G$. Vertical projection is $1$-Lipschitz and the hyperbolic area element below height $\tau$ is at least the Euclidean one divided by $\tau^2$, so $\mathcal L^2(X_\tau)\le\tau^2\,\mathrm{area}(\partial G)<\infty$.

Let $t\ge t_0$ and $p\in X_t$. The geodesic from $(0,t)$ to $(p,t)$ has top height $h=(|p|^2/4+t^2)^{1/2}$, so $[0,p]\subset X_\tau$ for $\tau\ge h$. For almost every $q\in[0,|p|]$ the line through $qp/|p|$ orthogonal to $[0,p]$ meets $X_\tau$ but is not contained in it, so it meets $\partial X_\tau$; by Eilenberg's inequality~\cite[2.10.25]{Federer} $\mathcal H^1(\partial X_\tau)\ge|p|$, and $\partial X_\tau\times\{\tau\}\subset\partial G$. The boundary $\partial G$ is locally Lipschitz, so the coarea inequality for the $1$-Lipschitz function $\log t$~\cite[3.2.22]{Federer} gives $\mathrm{area}(\partial G\cap\{h\le t\le2h\})\ge|p|/(2h)$.

If $s(t_1)=\infty$ for some $t_1$, which we may take $\ge t_0$, choose $p_k\in X_{t_1}$ with $|p_{k+1}|\ge9|p_k|\to\infty$; the bands $[h_k,2h_k]$ are disjoint and carry area $\ge1/2$ each, a contradiction. If $s(t_k)\ge t_k$ along $t_k\to\infty$, choose $|p_k|\ge s(t_k)/2$ with $|p_{k+1}|\ge9|p_k|$; then $h_k\in[|p_k|/2,\,2.07|p_k|]$, the bands are disjoint and carry area $\ge1/\sqrt{17}$ each, again a contradiction. Hence $s(t)<t$ and $h\le1.12\,t$ for large $t$. Using the bands $[h(t),2h(t)]$ for $t=2^k$, each point lies in at most two of them, and summing gives $\sum_k s(2^k)2^{-k}<\infty$, which is~\ref{G3}. The planar case is the same with $\mathcal H^1(X_\tau)\ge|p|$.
\end{proof}

\subsection{Far-out nearest points}
\begin{lemma}\label{lem:nearest}
Let $K$ be closed and convex with $(0,t_0)\in K$ and $K\cap\{\tau\le t\}\subset\{|x|\le s(t)\}$. For every $c$ and every nearest point $(x_\pi,t_\pi)$ of $K$ to $(c,0)$,
\[
\rho_K(c)^2\le|c|^2+t_0^2,\qquad|x_\pi|\le s(t_\pi),\qquad t_\pi^2\le2|c|\,s(t_\pi)+t_0^2 .
\]
In particular $t_\pi\le m(|c|)$, where $m(r)=\sup\{\sigma:\sigma^2\le2r\,s(\sigma)+t_0^2\}$, and under~\ref{G3}, $m(r)=o(r)$.
\end{lemma}

\begin{proof}
If $|c|\ge s(t_\pi)$, then $(|c|-s(t_\pi))^2+t_\pi^2\le\rho^2\le|c|^2+t_0^2$. If $|c|<s(t_\pi)$, then $t_\pi^2\le\rho^2\le|c|^2+t_0^2\le2|c|\,s(t_\pi)+t_0^2$. Finally~\ref{G3} and monotonicity give $s(t)/t\to0$.
\end{proof}

Along the ray $c=ru_\theta$ the chart metric has radial element
\[
\frac{\sqrt{1-(\partial_r\rho)^2}}{\rho}\,dr=\frac{|q_\perp|}{\rho^2}\,dr,\qquad q_\perp=(x_\pi\cdot u_\theta^\perp,\ t_\pi),
\]
at almost every $r$, and $|q_\perp|\le t_\pi+s(t_\pi)\le2m(r)$, $\rho\ge r/2$ for $r\ge r_0(s,t_0)$.

\begin{lemma}\label{lem:band}
Assume~\ref{G3}. For $R\ge r_0(s,t_0)$ the chart length of the ray $\{ru_\theta:r\ge R\}$ is at most
\[
B(R)=8\Bigl[\frac{m(R)}{R}+32\int_{m(R)/2}^\infty\frac{s(\sigma)}{\sigma^2}\,d\sigma\Bigr],
\]
uniformly in $\theta$ and for every $K$ as in Lemma~\ref{lem:nearest}. We have $B(R)\to0$, and $B$ depends only on $s$ and $t_0$. We set $B(R)=\infty$ for $R<r_0$.
\end{lemma}

\begin{proof}
The length is at most $8\int_R^\infty m(r)r^{-2}dr\le8[m(R)/R+\int_{m(R)}^\infty d\tau/r(\tau)]$, where $r(\tau)=\inf_{\sigma>\tau}(\sigma^2-t_0^2)/(2s(\sigma))\ge1/(4F(\tau))$ for $\tau\ge\sqrt2\,t_0$, with $f=s/\sigma^2$ and $F(\tau)=\sup_{\sigma>\tau}f$. Since $s$ is nondecreasing, $2^j\sup_{[2^j,2^{j+1}]}f\le4\int_{2^{j+1}}^{2^{j+2}}f$, and summing a geometric series gives $\int_{\tau_1}^\infty F\le8\int_{\tau_1/2}^\infty f$.
\end{proof}

\subsection{The Rim Theorem}
Let $W_G$ denote the lower chart of $G$ with its chart metric; it is the part of the dual of $G$ consisting of supporting planes not through $\infty$.

\begin{theorem}[Theorem C]\label{thm:rim}
Let $G$ satisfy~\ref{G1}--\ref{G3}.
\begin{enumerate}[label=(\roman*)]
\item For all $c,c'\in\R^2$, writing $\theta(c)$ for the argument of $c$,
\begin{equation}\label{eq:rim}
d_{W_G}(c,c')\ge|\theta(c)-\theta(c')|_{S^1}-2B(\min(|c|,|c'|)).
\end{equation}
\item The metric completion $\overline{W}_G$ is homeomorphic to the closed disc $\R^2\cup S^1_\infty$, the boundary point $r(\theta)$ being $\lim_{R\to\infty}Ru_\theta$, and
\[
d_{\overline W_G}(r(\theta_1),r(\theta_2))=|\theta_1-\theta_2|_{S^1}\qquad(\text{circle of length }2\pi).
\]
In particular every path in $\overline W_G$ between two boundary points is at least as long as the shorter boundary arc between them.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Fix $S\ge t_0$ and $T>S$, and put $G_S=G\cap\{t\le S\}$. It is compact, since it lies in $\{|x|\le s(S),\ t\le S\}$ and stays away from $\{t=0\}$ by~\ref{G2}. Let $p_T=(0,T)\in G$ and $K=\conv(G_S\cup\{p_T\})\subset G$. By Lemma~\ref{lem:I1}, the dual sphere $L_K\cup C_K\cup U_K$ of $K$ is CAT(1).

\emph{A round cap.} By~\eqref{eq:hull}, $R_K(c)=\max(\sqrt{|c|^2+T^2},\sup_{y\in G_S}|(c,0)-y|)$, and the second term is at most $\sqrt{(|c|+s(S))^2+S^2}$. Hence $R_K(c)=\sqrt{|c|^2+T^2}$ for $|c|\le r^*:=(T^2-S^2-s(S)^2)/(2s(S))$ (with $r^*=\infty$ if $s(S)=0$). On this set, writing $|c|=T\tan\varphi$, the upper chart metric is exactly $d\varphi^2+\sin^2\varphi\,d\theta^2$. Thus $U_K$ contains an open round cap $D_T=\{\varphi<\pi/2-\alpha_T\}$ with $\cot\alpha_T=r^*/T\to\infty$ as $T\to\infty$. Along an upper radial ray from $\partial D_T$ to $C_K$, the part where the farthest point is $p_T$ has element $d\varphi$, of total length at most $\alpha_T$; elsewhere the farthest point $f$ lies in $G_S$, $|q_\perp(f)|\le S+s(S)$ and $R_K\ge|c|$. So the ray has length at most $w_T:=\alpha_T+(S+s(S))/r^*\to0$.

\emph{The hemisphere argument.} Round segments of length $<\pi$ with endpoints in the open cap $D_T$ are local geodesics of the CAT(1) dual sphere of $K$, hence geodesics. By continuity, the distance of $K^*$ agrees with the round distance on pairs of points of $\overline D_T$ at round distance $<\pi$, and $d(y,y^*)=\pi-2\alpha_T$ for antipodal points $y,y^*$ of $\partial D_T$. Let $y,y'\in\partial D_T$ have azimuth difference $\phi\in[0,\pi]$, and let $y^*$ be the point at azimuth difference $\pi$ from $y$. Since $\cos d_{\mathrm{round}}(y^*,y')=\sin^2\alpha_T-\cos^2\alpha_T\cos\phi\ge\cos(\pi-\phi)$, we get $d(y,y')\ge(\pi-2\alpha_T)-(\pi-\phi)=\phi-2\alpha_T$. The point $C_K(\theta)$ is the common endpoint of the lower radial ray at azimuth $\theta$ and the upper radial ray at azimuth $\theta+\pi$, so
\begin{equation}\label{eq:capbound}
d_{K^*}(C_K(\theta_1),C_K(\theta_2))\ge|\theta_1-\theta_2|_{S^1}-2\alpha_T-2w_T .
\end{equation}

\emph{Transfer.} Let $|c^i|\ge R\ge r_0$ and let $\gamma\subset W_G$ join $c^1$ to $c^2$ with length at most $d_{W_G}(c^1,c^2)+\eps$; then $\gamma\subset\{|c|\le R'\}$ for some $R'$. If $S\ge\max(t_0,m(R'))$, every nearest point of $G$ to $(c,0)$ with $|c|<R'$ has height at most $S$ (Lemma~\ref{lem:nearest}) and lies in $G_S$. By~\eqref{eq:hull}, $\rho_K=\min(\rho_{G_S},\sqrt{|c|^2+T^2})$, and $\sqrt{|c|^2+T^2}>\sqrt{|c|^2+t_0^2}\ge\rho_G$; hence $\rho_K=\rho_G$ on $\{|c|<R'\}$, and $\gamma$ has the same length in $L_K$. The lower radial rays from $c^i$ to $C_K(\theta(c^i))$ have length at most $B(R)$ by Lemma~\ref{lem:band}, applied to $K\subset G$. Therefore $d_{K^*}(C_K(\theta(c^1)),C_K(\theta(c^2)))\le d_{W_G}(c^1,c^2)+\eps+2B(R)$. Combining with~\eqref{eq:capbound}, letting $T\to\infty$ and then $\eps\to0$ gives~\eqref{eq:rim}.

(ii) Radial lengths beyond $R$ are at most $B(R)\to0$, so $r(\theta)$ exists. On compact sets the chart is uniformly spacelike (Lemma~\ref{lem:dome}(b)), so a Cauchy sequence either converges in $W_G$ or leaves every compact set. In the latter case $\theta(c_k)$ is Cauchy by~\eqref{eq:rim}, with limit $\theta$, and $d(c_k,r(\theta))\to0$: the circle coefficient satisfies $g(\partial_\theta,\partial_\theta)\le r^2/\rho^2\to1$, because $\rho\ge r-s(t_\pi)$ and $s(t_\pi)\le m(r)=o(r)$, and radial tails are at most $B$. Distinct $\theta$ give distinct limits by~\eqref{eq:rim}. The radial compactification of $\R^2$ therefore maps continuously and bijectively onto $\overline W_G$, hence homeomorphically. The inequality $\ge$ in (ii) is~\eqref{eq:rim} as $R\to\infty$, and $\le$ follows from circle arcs of radius $R\to\infty$.
\end{proof}

\begin{remark}
For the vertical ray $G=\{0\}\times[t_0,\infty)$ one has $\rho_G=(|c|^2+t_0^2)^{1/2}$, and $\overline W_G$ is the closed round hemisphere. In coordinates $(w,\theta)=(1/r,\theta)$ near the boundary, the chart metric is approximately $(d\theta-a\,dw)^2+t_\pi^2\,dw^2$ with $a=x_\pi\cdot u_\theta^\perp$, so $\theta$ is not $(1+o(1))$-Lipschitz near the rim; this is why (ii) is derived from~\eqref{eq:rim}.
\end{remark}

\section{Convergence and rigidity}\label{sec:tools}

\subsection{Rigidity on discs}
\begin{lemma}\label{lem:rigidity}
Let $D\subset\R^2$ be an open disc and let $\delta\le\delta'$ be metrics on $D$ such that
\begin{enumerate}[label=(\arabic*)]
\item locally $c|x-y|\le\delta(x,y)\le\delta'(x,y)\le C|x-y|$, and both are locally length metrics;
\item $(D,\delta)$ is locally isometric to open subsets of a CAT(1) sphere;
\item $\Haus_\delta=\Haus_{\delta'}$ on Borel sets.
\end{enumerate}
Then $\delta=\delta'$ locally.
\end{lemma}

\begin{proof}
(a) Near any point, take a closed disc neighbourhood with its induced intrinsic metric, which agrees with $\delta$ on small sets because $\delta$ is locally a length metric, and take isothermal coordinates $\varphi\colon\Omega\to V$ for it \cite[Theorem~II]{Res60a}, \cite[Theorem~7.1.2]{Res93}, with length element $e^u|dz|$ and $u=\frac1{2\pi}(p_{\omega^+}-p_{\omega^-})+h$, where $p_\mu(z)=\int\log\frac{1}{|z-\zeta|}\,d\mu(\zeta)$, $h$ is harmonic, and $\omega$ is the curvature \cite[Theorem~8.1.7]{Res93}. By Corollary~\ref{cor:omegaplus} and~(2), $\omega^+\le\Haus_\delta$, which has no atoms; by Reshetnyak's estimate \cite[proof of Theorem~3.1]{Res60b}, in the form of~\cite[Lemma~4.1]{Fillastre} and after moving the part of $\omega$ far from the point into the harmonic term, $e^{2u}\in L^p_{\mathrm{loc}}$ for all $p<\infty$. Hence $\omega^+$ has an $L^p_{\mathrm{loc}}$ density, so $p_{\omega^+}$ is continuous, and $u$ is upper semicontinuous, locally bounded above, and finite outside a polar set~\cite{Ransford}. Moreover $\Haus_\delta=e^{2u}dz$ \cite[Theorem~6.21]{Fillastre}.

(b) The chart $\varphi$ is locally Lipschitz into $\delta$, since $e^u$ is locally bounded, and into $\delta'$, since $\delta'\le C|\cdot|\le(C/c)\delta$.

(c) By Kirchheim's theorem~\cite{Kirchheim94}, $\varphi$ has metric differentials $N_z$ into $\delta$ and $N'_z$ into $\delta'$ for almost every $z$, with $N_z\le N'_z$. At every point of metric differentiability $N_z\le e^{u(z)}|\cdot|$, because $\delta(\varphi z,\varphi(z+ra))\le\int_0^re^{u(z+sa)}|a|\,ds$ and $u$ is upper semicontinuous. The area formula and (a) give $J(N_z)=e^{2u(z)}$ almost everywhere, so $N_z=e^{u(z)}|\cdot|$. Then $N'_z$ is a norm with $N'_z\ge N_z$ and, by~(3), $J(N'_z)=J(N_z)$; hence $N'_z=e^{u(z)}|\cdot|$ almost everywhere.

(d) For close $x,y\in V$ take a broken line $K$ from $\varphi^{-1}x$ to $\varphi^{-1}y$ with $\int_Ke^u|dz|\le\delta(x,y)+\eps$ \cite[\S1]{Res63}, \cite[Definition~4.13]{Fillastre}. For almost every small $v$, the curve $K+v$ meets the set where (c) fails in a null set of times, and Kirchheim's length formula gives $\delta'(\varphi(K(0)+v),\varphi(K(1)+v))\le\int e^{u(K(t)+v)}|K'(t)|\,dt$. By reverse Fatou, the $\limsup$ of the right side as $v\to0$ is at most $\int_Ke^u|dz|$, and continuity of $\delta'$ gives $\delta'(x,y)\le\delta(x,y)+\eps$.
\end{proof}

\subsection{Lower charts of converging bodies}
In this subsection $K_n$ are closed convex sets, $G$ is closed and convex, $C\subset\R^2$ is compact and $C'$ is its closed $1$-neighbourhood. We assume that $o=(0,1)\in K_n\cap G$, that $K_n\cup G\subset\{t\ge1\}$, and that $K_n\to G$ in the Hausdorff sense on compact subsets of $\Hy^3$. We write $\rho_n=\rho_{K_n}$, $\rho=\rho_G$, $\mathrm{ch}_n\colon\R^2\to K_n^*$ for the lower chart of $K_n$, $\delta_n$ for its chart metric, and $\delta_G$ for the chart metric of $G$.

\begin{lemma}\label{lem:chart}
\begin{enumerate}[label=(\alph*)]
\item For $c\in C'$, $\rho_n(c)^2\le|c|^2+1$, all nearest points lie in a fixed compact set $Q\subset\{t\ge1\}$, and $\rho_n\to\rho$ uniformly on $C'$.
\item Supergradients of $\rho_n$ converge to $\nabla\rho$ at every interior point of $C'$ where $\rho$ is differentiable, in particular almost everywhere on $C'$.
\item With $\rho_{\max}=\max_{C'}(|c|^2+1)^{1/2}$ and $\eta=1/\rho_{\max}$, every supergradient satisfies $|\nabla\rho_n|^2\le1-\eta^2$ on $C'$, and likewise for $\rho$.
\item $\delta_n\le|\cdot|$, a path from $C$ leaving $C'$ has chart length at least $\eta/\rho_{\max}$, and $\delta_n(c,c')\ge\eta\min(|c-c'|,1)/\rho_{\max}$ for $c,c'\in C$. For $|c-c'|<r_C:=\eta/\rho_{\max}$ the distance in the whole dual sphere of $K_n$ between the corresponding planes equals $\delta_n(c,c')$, and it never exceeds $\delta_n(c,c')$. The bounds $\delta_G\le|\cdot|$ and $\delta_G(c,c')\ge\eta\min(|c-c'|,1)/\rho_{\max}$ hold likewise.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $o\in K_n$, $\rho_n(c)\le|(c,0)-o|=(|c|^2+1)^{1/2}$. This confines the nearest points for $c\in C'$ to a fixed compact set $Q\subset\{t\ge1\}$, and $\rho_n\to\rho$ uniformly on $C'$ by the local Hausdorff convergence $K_n\to G$. (b) The functions $\rho_n^2-|c|^2$ and $\rho^2-|c|^2$ are concave by Lemma~\ref{lem:dome}(a) and converge uniformly on $C'$ by (a), so supergradients converge at points of differentiability of the limit~\cite[Theorem~24.5]{Rockafellar}. (c) is Lemma~\ref{lem:dome}(b) with $t_{\min}=1$ and $\rho_n,\rho\le\rho_{\max}$. In (d), $\delta_n\le|\cdot|$ because $\rho_n\ge1$, and the lower bound uses that the length integrand is at least $\sqrt{1-(1-\eta^2)}\,|\gamma'|/\rho_{\max}$ on $C'$. A path in $K_n^*$ starting in $\mathrm{ch}_n(C)$ and leaving $\mathrm{ch}_n(C')$ therefore has length at least $\eta/\rho_{\max}>|c-c'|\ge\delta_n(c,c')$. So near-minimizers stay in $\mathrm{ch}_n(C')$, where both length structures agree; and chart paths are paths in $K_n^*$.
\end{proof}

\begin{lemma}\label{lem:usc}
\begin{enumerate}[label=(\alph*)]
\item $\limsup_n\delta_n(c,c')\le\delta_G(c,c')$ for all $c,c'$.
\item For Borel $A\subset C$, $|A|_{\delta_n}\to|A|_{\delta_G}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix a Lipschitz $\gamma$ with $\delta_G$-length at most $\delta_G(c,c')+\eps$. Since $\rho_n\circ\gamma\to\rho\circ\gamma$ uniformly with uniformly bounded derivatives, $(\rho_n\circ\gamma)'\to(\rho\circ\gamma)'$ weakly-$*$ in $L^\infty$. The functional $v\mapsto\int\sqrt{|\gamma'|^2-v^2}\,w\,dt$ is weakly-$*$ upper semicontinuous for continuous $w>0$, since its integrand is concave, and $1/\rho_n\to1/\rho$ uniformly. (b) follows from Lemma~\ref{lem:dome}(c), Lemma~\ref{lem:chart}(b),(c) and dominated convergence.
\end{proof}

\section{The Escape Lemma}\label{sec:escape}

Throughout this section $d$ is a CAT(1) metric on $S^2$ with $\sys(d)>2\pi$, the $d_n$ are smooth metrics on $S^2$ with $d_n\to d$ uniformly and $\limsup_n|A|_{d_n}\le|A|_d$ for closed $A\subset S^2$, the $K_n\subset\Hy^3$ are smooth strictly convex bodies, and $\psi_n\colon(K_n^*,\delta_{K_n})\to(S^2,d_n)$ are isometries.

\begin{theorem}[Theorem B]\label{thm:escape}
The diameters of the $K_n$ are bounded.
\end{theorem}

The proof occupies the rest of this section. By the Gauss--Bonnet formula for the third fundamental form, $\mathrm{area}(\partial K_n)=|S^2|_{d_n}-4\pi$, which is bounded by some $A_0$. Suppose, to reach a contradiction, that $D_n=\diam K_n=d(A_n,B_n)\to\infty$ along a subsequence.

\subsection{Normalization at the ends}
Apply isometries so that $A_n=o=(0,1)$ and $B_n=(0,e^{D_n})$. The body $K_n$ lies in the hyperbolic ball $\overline B(B_n,D_n)$, which is the Euclidean ball with centre $(0,e^{D_n}\cosh D_n)$ and radius $e^{D_n}\sinh D_n$; its lowest point is $(0,1)$. Hence $K_n\subset\{t\ge1\}$. Passing to a subsequence, $K_n$ converges in the Hausdorff sense in the closed ball to $\overline{G_A}\cup\{\infty\}$, where $G_A\subset\{t\ge1\}$ is closed, convex and contains $o$, and:
\begin{itemize}[leftmargin=*]
\item $G_A$ contains the vertical ray above each of its points: if $x_n\in K_n$ converge to $x$, the segments $[x_n,B_n]\subset K_n$ converge to that ray;
\item $\infty$ is the only ideal point of $G_A$: if $x_n\in K_n$ tended to an ideal point $w\ne\infty$, the Gromov products $(x_n|B_n)_o$ would stay bounded and $d(x_n,B_n)$ would exceed $D_n$;
\item the boundary area of $G_A$ is at most $A_0$, by lower semicontinuity of boundary area under local Hausdorff convergence (De Giorgi's theorem~\cite[\S3.3]{AFP} when $G_A$ has interior; a projection argument when $G_A$ lies in a vertical plane, which is the only lower-dimensional case besides a ray).
\end{itemize}
By Lemma~\ref{lem:areaB}, $G_A$ satisfies~\ref{G1}--\ref{G3}. Passing to a further subsequence, we obtain in the same way a limit $G_B$ for the normalization at $B_n$; all subsequent limits are taken along a common subsequence. For $X\in\{A,B\}$ let $\mathrm{ch}^X_n\colon\R^2\to K_n^*$ be the lower chart of $K_n$ in the $X$-normalization; it is a continuous injection. Write $W_X$ for the lower chart of $G_X$ with its metric $\delta_X$.

\subsection{The caps}
\begin{lemma}\label{lem:localiso}
After passing to a subsequence, $\psi_n\circ\mathrm{ch}^X_n\to\iota_X$ locally uniformly on $\R^2$, where $\iota_X\colon\R^2\to(S^2,d)$ satisfies $d(\iota_Xc,\iota_Xc')\le\delta_X(c,c')$ for all $c,c'$, with equality whenever $c,c'$ lie in a compact set $C$ and $|c-c'|<r'_C$, for some $r'_C>0$. Thus $\iota_X$ is distance-preserving on small balls of $W_X$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:chart}(d), $d(\psi_n\mathrm{ch}_nc,\psi_n\mathrm{ch}_nc')\le|c-c'|+\|d_n-d\|_\infty$. This asymptotic equicontinuity into the compact space $(S^2,d)$, together with a diagonal argument, gives the limit $\iota_X$. Indeed, choose a countable dense set, extract convergent subsequences by compactness, and use the displayed bound to extend the convergence locally uniformly. Put $\delta_\infty(c,c')=d(\iota_Xc,\iota_Xc')$. Then $\delta_\infty=\lim\delta_{K_n}(\mathrm{ch}_nc,\mathrm{ch}_nc')\le\limsup\delta_n(c,c')\le\delta_X(c,c')$ by Lemmas~\ref{lem:chart}(d) and~\ref{lem:usc}(a), and $\delta_\infty(c,c')\ge\eta|c-c'|/\rho_{\max}$ for $|c-c'|<r_C$. So $\iota_X$ is locally injective, and locally open by invariance of domain.

Let $D$ be a small disc with $\iota_X(D)$ inside a $d$-ball of radius $<\pi/2$, which is convex. The restriction of $d$ to $\iota_X(D)$ agrees locally with the intrinsic metric of the open set $\iota_X(D)$, so $(D,\delta_\infty)$ satisfies conditions (1) and (2) of Lemma~\ref{lem:rigidity}, with $\delta'=\delta_X$.

For condition (3), let $A\subset D$ be compact and $\eta'>0$. For large $n$, $\psi_n\mathrm{ch}_n(A)\subset N_{\eta'}(\iota_XA)$, and $\Haus$ for $\delta_n$ agrees with $\Haus$ for $\delta_{K_n}$ on $\mathrm{ch}_n(A)$, by Lemma~\ref{lem:chart}(d). Hence, by Lemma~\ref{lem:usc}(b) and the area clause,
\[
|A|_{\delta_X}=\lim_n|A|_{\delta_n}=\lim_n|\psi_n\mathrm{ch}_nA|_{d_n}\le\limsup_n|\overline N_{\eta'}(\iota_XA)|_{d_n}\le|\overline N_{\eta'}(\iota_XA)|_d .
\]
Letting $\eta'\to0$ gives $|A|_{\delta_X}\le|\iota_XA|_d=|A|_{\delta_\infty}$. The reverse inequality holds because $\delta_\infty\le\delta_X$, and inner regularity gives (3). Lemma~\ref{lem:rigidity} yields $\delta_\infty=\delta_X$ locally.
\end{proof}

\begin{lemma}\label{lem:inj}
$\iota_X$ is injective. Hence $\iota_X$ is a homeomorphism onto an open disc $\Omega_X\subset S^2$ and a local isometry. Moreover:
\begin{enumerate}[label=(\alph*)]
\item $\iota_X$ extends to a $1$-Lipschitz map $\bar\iota_X\colon\overline W_X\to\overline\Omega_X$, and $\partial\Omega_X=\bar\iota_X(\partial\overline W_X)$ has length at most $2\pi$;
\item every path $\sigma$ in $\overline\Omega_X$ whose interior lies in $\Omega_X$ and whose endpoints $p,q$ lie in $\partial\Omega_X$ lifts to a path in $W_X$ of the same length, ending at boundary points $r(\theta_p),r(\theta_q)$ (which depend on $\sigma$, since $\bar\iota_X$ need not be injective on the boundary), and
\[
L(\sigma)\ge|\theta_p-\theta_q|_{S^1}\ge L\bigl(\bar\iota_X(\text{shorter boundary arc from }r(\theta_p)\text{ to }r(\theta_q))\bigr);
\]
\item for $a\in\Omega_X$ and $b\notin\overline\Omega_X$, the curve $\bar\iota_X(\partial\overline W_X)$ has winding number $1$ about $a$ in $S^2\smallsetminus\{b\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose $\iota_X(c)=\iota_X(c')$ with $c\ne c'$. Choose disjoint closed discs $D\ni c$, $D'\ni c'$ on which $\iota_X$ is distance-preserving. Then $V=\iota_X(D)\cap\iota_X(D')$ contains a nonempty open set, so $|V|_d>0$. Since $\mathrm{ch}_n$ is injective, the sets $\psi_n\mathrm{ch}_n(D)$ and $\psi_n\mathrm{ch}_n(D')$ are disjoint, and their total $d_n$-area tends to $|D|_{\delta_X}+|D'|_{\delta_X}=|\iota_XD|_d+|\iota_XD'|_d$. Both lie in $N_{\eta'}(\iota_XD\cup\iota_XD')$. The area clause and $\eta'\to0$ bound the total by $|\iota_XD\cup\iota_XD'|_d=|\iota_XD|_d+|\iota_XD'|_d-|V|_d$, a contradiction.

For (a): $\iota_X$ is $1$-Lipschitz, so it extends to the completion, which is compact by Theorem~\ref{thm:rim}(ii). If $p\in\partial\Omega_X$ and $\iota_X(w_k)\to p$, a subsequence of $w_k$ converges in $\overline W_X$; its limit is not in $W_X$, since $\Omega_X$ is open and $\iota_X$ is a homeomorphism onto it, so it is a boundary point. Conversely $\bar\iota_X(\partial\overline W_X)\cap\Omega_X=\emptyset$. The length bound follows from Theorem~\ref{thm:rim}(ii).

For (b): the lift $\iota_X^{-1}\circ\sigma$ on the open interval has the same length and, by completeness, converges at its ends to boundary points. The inequality is Theorem~\ref{thm:rim}(ii), and $\bar\iota_X$ is $1$-Lipschitz.

For (c): $\bar\iota_X(\partial\overline W_X)$ is the uniform limit, in $S^2\smallsetminus\{a,b\}$, of the curves $\iota_X(\{|c|=R\})$ as $R\to\infty$, because radial tails have length at most $B(R)$ (Lemma~\ref{lem:band}).
\end{proof}

\begin{lemma}\label{lem:disjoint}
$\Omega_A\cap\Omega_B=\emptyset$.
\end{lemma}

\begin{proof}
For compact discs $D_A,D_B\subset\R^2$, the planes $\mathrm{ch}^A_n(D_A)$ touch $K_n$ within a bounded distance $r_A$ of $A_n$, by Lemma~\ref{lem:chart}(a) in the $A$-normalization; likewise for $B$. For $D_n>r_A+r_B$ the touching points differ. Since $K_n$ is strictly convex, each supporting plane touches it at a single point, so the two families of planes are disjoint. If $\iota_A(D_A)\cap\iota_B(D_B)$ had positive area, the counting argument of Lemma~\ref{lem:inj} would give a contradiction. Both maps are open, so $\Omega_A\cap\Omega_B=\emptyset$.
\end{proof}

\subsection{The annulus argument}
Let $R_0=S^2\smallsetminus(\Omega_A\cup\Omega_B)$. It is compact, it contains $\partial\Omega_A\cup\partial\Omega_B$, and it is nonempty. Fix $a\in\Omega_A$ and $b\in\Omega_B$, put $\eps_0=\min(\pi/2,d(a,R_0),d(b,R_0))>0$, and let $\mathcal C$ be the class of closed curves in $R_0$ with winding number $1$ about $a$ in $S^2\smallsetminus\{b\}$.

If two closed curves in $R_0$ are uniformly $\eps$-close with $\eps<\eps_0$, the geodesic homotopy between them stays within $\eps$ of $R_0$, so it avoids $a$ and $b$; hence they have the same winding number. By Lemma~\ref{lem:inj}(a),(c), $\bar\iota_A(\partial\overline W_A)\in\mathcal C$ has length at most $2\pi$. Constant-speed parametrizations of a length-minimizing sequence in $\mathcal C$ are uniformly Lipschitz, so a subsequence converges uniformly to a closed curve $\gamma\subset R_0$, which lies in $\mathcal C$. By lower semicontinuity of length~\cite[2.6]{AKP}, $\gamma$ minimizes length in $\mathcal C$ and $L(\gamma)\le2\pi$.

\begin{lemma}
\label{lem:localgeod}The curve $\gamma$, parametrized by arc length, is a closed local geodesic of $(S^2,d)$.
\end{lemma}

\begin{proof}
Let $p=\gamma(s)$ and $q=\gamma(s+h)$ with $L(\gamma|_{[s,s+h]})<\eps_0/3$, and let $\sigma$ be a geodesic from $p$ to $q$, parametrized with constant speed. The set $\sigma^{-1}(\Omega_A\cup\Omega_B)$ is a countable union of open intervals $I_j$, and on each the restriction of $\sigma$ is a path as in Lemma~\ref{lem:inj}(b). Replace $\sigma|_{I_j}$ by the image of the shorter boundary arc, parametrized with speed at most that of $\sigma$; this is possible since that arc is no longer. The resulting curve $\sigma'$ is Lipschitz, lies in $R_0$, and at density points of the complement of $\bigcup I_j$ its metric derivative equals that of $\sigma$; hence $L(\sigma')\le L(\sigma)=d(p,q)$. The loop formed by $\gamma|_{[s,s+h]}$ and $\sigma'$ lies in a ball of radius $<\eps_0$, which is convex, hence contractible, and misses $a$ and $b$. So replacing $\gamma|_{[s,s+h]}$ by $\sigma'$ gives a curve in $\mathcal C$, and minimality yields $L(\gamma|_{[s,s+h]})\le d(p,q)$.
\end{proof}

The curve $\gamma$ is nonconstant, and it is not a multiple of a shorter closed local geodesic, since closed local geodesics in a CAT(1) space have length at least $2\pi$. So $\gamma$ is a closed local geodesic of length at most $2\pi$, hence exactly $2\pi$, and $\sys(d)\le2\pi$. This contradiction proves Theorem~\ref{thm:escape}.

\begin{remark}
In the escaping regime without the hypothesis $\sys(d)>2\pi$, the case $\partial\Omega_A=\partial\Omega_B$ occurs, for instance for hulls of two far-apart balls, where $R_0$ is a circle of zero area and $\gamma=\partial\Omega_A$. Self-pinching of $\bar\iota_X$ on the boundary, contacts between $\partial\Omega_A$ and $\partial\Omega_B$, and minimizers running along a boundary need no separate treatment. If $G_X$ is a vertical ray, $\Omega_X$ is an open round hemisphere.
\end{remark}

\subsection{Caps and rank-one limits under group actions}\label{sec:general}
The arguments of \S\S\ref{sec:tools}--\ref{sec:escape} are used again in \S\S\ref{sec:genus2}--\ref{sec:torus} for bodies invariant under a group. We state the versions needed there.

\emph{Standing hypotheses (S).}
\begin{itemize}[leftmargin=*]
\item $X$ is a closed surface with metrics $d_n\to d$ uniformly. The metric $d$ has curvature at most $1$, the area measures converge weakly, and $\limsup_n|A|_{d_n}\le|A|_d$ for closed $A$.
\item $K_n\subset\Hy^3$ are closed convex sets with $o=(0,1)\in K_n$, converging on compact sets to a closed convex set $G_\infty$.
\item For every compact $C\subset\R^2$, the nearest points of $K_n$ to $(c,0)$, $c\in C$, have height at least $\frac12$ for large $n$.
\item $\Gamma_n$ is a group of isometries preserving $K_n$ and acting freely on a $\Gamma_n$-invariant surface $\Sigma_n$ of supporting planes of $K_n$. The quotient $X_n=\Sigma_n/\Gamma_n$ is a closed surface with its induced length metric, and $\psi_n\colon X_n\to(X,d_n)$ are isometries.
\item The covering $\Sigma_n\to X_n$ is an isometry on balls of radius $\sigma_0>0$, for all $n$.
\item For every compact $C$ and large $n$, the lower chart $\mathrm{ch}_n$ of $K_n$ maps $C$ into $\Sigma_n$.
\end{itemize}
We write $\pi_n\colon\Sigma_n\to X_n$ and $\delta_n$ for the chart metric of $K_n$. The trivial group with $\Sigma_n=K_n^*$, $X=S^2$ and $\sigma_0=\pi$ is the setting of \S\ref{sec:escape}, where only the closed-set area clause is used. Lemma~\ref{lem:usc} holds under (S) with the same proof.

\begin{lemma}\label{lem:chartcover}
Assume (S) and let $C\subset\R^2$ be compact. The conclusions of Lemma~\ref{lem:chart} hold with $t_{\min}=\frac12$, that is, with $\delta_n\le2|\cdot|$ and $\eta=1/(2\rho_{\max})$. Moreover there are $r_C>0$ and $n_C$ such that $d_{X_n}(\pi_n\mathrm{ch}_nc,\pi_n\mathrm{ch}_nc')=\delta_n(c,c')$ for $n\ge n_C$ and $c,c'\in C$ with $|c-c'|<r_C$.
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{lem:chart} with $t_{\min}=\frac12$. A path in $\Sigma_n$ starting in $\mathrm{ch}_n(C)$ and leaving $\mathrm{ch}_n(C')$ has length at least $\eta/(2\rho_{\max})$. So for $|c-c'|<r_C:=\min(\eta/(2\rho_{\max}),\sigma_0)/2$, near-minimizers in $\Sigma_n$ stay in $\mathrm{ch}_n(C')$, where the length structures agree. Their length is less than $\sigma_0$, so $\pi_n$ preserves the distance.
\end{proof}

\begin{lemma}[Cap Lemma]\label{lem:cap}
Assume (S), that $G_\infty$ satisfies~\ref{G1}--\ref{G3}, and that for every compact $C$ the map $\pi_n\circ\mathrm{ch}_n$ is injective on $C$ for large $n$. Then along a subsequence $\psi_n\circ\pi_n\circ\mathrm{ch}_n\to\iota$ locally uniformly. The limit $\iota\colon W_{G_\infty}\to(X,d)$ is a homeomorphism onto an open disc $\Omega$ and is distance-preserving on small balls. Moreover:
\begin{enumerate}[label=(\alph*)]
\item $\iota$ extends to a $1$-Lipschitz map $\bar\iota\colon\overline W_{G_\infty}\to\overline\Omega$, and $\partial\Omega=\bar\iota(\partial\overline W_{G_\infty})$ has length at most $2\pi$;
\item every path in $\overline\Omega$ with interior in $\Omega$ and endpoints in $\partial\Omega$ lifts to a path in $W_{G_\infty}$ of the same length, ending at boundary points $r(\theta_1),r(\theta_2)$, and its length is at least $|\theta_1-\theta_2|_{S^1}$, which is at least the length of the image of the shorter boundary arc;
\item for $a\in\Omega$, $\partial\Omega$ is the uniform limit of the curves $\iota(\{|c|=R\})$ as $R\to\infty$, through radial homotopies in $\overline\Omega\smallsetminus\{a\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Repeat the proofs of Lemmas~\ref{lem:localiso} and~\ref{lem:inj} with $\psi_n$ replaced by $\psi_n\circ\pi_n$ and the dual sphere replaced by $X_n$. The only changes are as follows.
\begin{itemize}[leftmargin=*]
\item Distances at small scales are computed by Lemma~\ref{lem:chartcover}.
\item The rigidity Lemma~\ref{lem:rigidity} is applied with hypothesis (2) in the form of Remark~\ref{rem:rigidity2}.
\item In the counting argument for injectivity, disjoint discs in $C$ have disjoint images in $X_n$ because $\pi_n\circ\mathrm{ch}_n$ is injective on $C$.
\item The convex balls of radius less than $\pi/2$ used in Lemma~\ref{lem:localiso} are replaced by balls below a local convexity radius of $(X,d)$.
\end{itemize}
Part (c) is Lemma~\ref{lem:inj}(c) with $b$ deleted.
\end{proof}

\begin{lemma}[One cap]\label{lem:onecap}
Let $(X,d)$ be a closed surface of genus at least one and curvature at most $1$, and let $\Omega$ be as in Lemma~\ref{lem:cap}. Then $(X,d)$ has a non-constant contractible closed local geodesic of length at most $2\pi$.
\end{lemma}

\begin{proof}
Fix $a\in\Omega$ and put $R_0=X\smallsetminus\Omega$ and $\eps_0=\min(r_X,d(a,R_0))$, where $r_X$ is a radius below which balls of $(X,d)$ are convex. Let $\mathcal C$ be the set of closed curves in $R_0$ that are freely homotopic in $X\smallsetminus\{a\}$ to a small loop around $a$. Then:
\begin{itemize}[leftmargin=*]
\item $\partial\Omega\in\mathcal C$ by Lemma~\ref{lem:cap}(c).
\item Curves in $R_0$ at uniform distance less than $\eps_0$ are homotopic in $X\smallsetminus\{a\}$ by geodesic homotopy. So $\mathcal C$ is closed under uniform limits, and by Arzel\`a--Ascoli it contains a length minimizer $\gamma$.
\item The loop around $a$ is a product of commutators of generators of the free group $\pi_1(X\smallsetminus\{a\})$, hence nontrivial, so $\gamma$ is not constant.
\item The argument of Lemma~\ref{lem:localgeod}, with ``misses $a$'' in place of ``misses $a$ and $b$'', shows that $\gamma$ is a closed local geodesic.
\item It has length at most $L(\partial\Omega)\le2\pi$, and it is contractible in $X$.
\end{itemize}
\end{proof}

\begin{lemma}[Rank one]\label{lem:rankone}
Assume (S). Suppose there are $\beta_n\in\Gamma_n\smallsetminus\{1\}$ converging, in the normalized model, to a translation $\tau\ne0$ fixing $\infty$. Suppose $G_\infty$ is $\tau$-invariant, upward closed, contained in $\{t\ge1\}$, and has $\infty$ as its only ideal point. Suppose that for every compact $C$ there is $k_C$ such that, for large $n$, $\pi_n\mathrm{ch}_nc=\pi_n\mathrm{ch}_nc'$ with $c,c'\in C$ implies $\mathrm{ch}_nc'=\beta_n^k\mathrm{ch}_nc$ for some $|k|\le k_C$. Finally suppose $\sup_n|X_n|<\infty$. Then for every $s>0$ and all large $n$, $X_n$ contains a loop of length less than $s$ freely homotopic to the image of $\beta_n$; in particular an essential loop.
\end{lemma}

\begin{proof}
First, $\rho_{G_\infty}(c)\to\infty$ as the component of $c$ transverse to $\tau$ tends to infinity. Otherwise $\rho_{G_\infty}\le M+1$ on infinitely many discs of radius less than $\min(1,|\tau|/2)$ that are disjoint modulo $\tau$. On them the area density $t_\pi/\rho^3$ is at least $(M+1)^{-3}$. Any finite number of these discs lies in a compact set $C$. Since $\beta_n^k\to\tau^k$ for $|k|\le k_C$, their images in $X_n$ are disjoint for large $n$. By Lemma~\ref{lem:usc}(b) the total area of these images tends to that in $G_\infty$, which exceeds $\sup_n|X_n|$ once enough discs are taken, a contradiction.

Now choose $c$ with $\rho_{G_\infty}(c)>|\tau|(1+2/s)$. The chart segment from $c$ to $c+\tau$ has length at most $|\tau|/(\rho(c)-|\tau|)<s$. Write $\beta_n\mathrm{ch}_n(c)=\mathrm{ch}_n(c_n')$ with $c_n'\to c+\tau$. By Lemma~\ref{lem:usc}(a), for large $n$ there is a chart path of $K_n$ from $c$ to $c_n'$ of length less than $s$. It projects to a loop of $X_n$ freely homotopic to the image of $\beta_n$.
\end{proof}

\begin{remark}\label{rem:rigidity2}
Lemma~\ref{lem:rigidity} uses its hypothesis (2) only through local curvature bounds and the inequality $\omega^+\le\Haus$. So it holds with (2) replaced by: \emph{(2$'$) $(D,\delta)$ is locally isometric to open subsets of a closed surface of curvature at most~$1$.} Such surfaces have bounded curvature without cusps~\cite[Theorems~1.1 and~1.5]{CHRT25}, and $\omega^+\le\Haus$ by Corollary~\ref{cor:omegaplus} and Remark~\ref{rem:closedsurf}.
\end{remark}

\section{Proof of Theorem A}\label{sec:proofA}

\subsection{Approximation}
By Proposition~\ref{prop:smoothing} there are smooth metrics $\tilde d_n$ on $S^2$ with curvature at most $1$, converging uniformly to $d$, with $\limsup_n|A|_{\tilde d_n}\le|A|_d$ for closed $A$ and $|S^2|_{\tilde d_n}\to|S^2|_d$.

\begin{lemma}[{\cite[Lemma~6.45]{PaperIII}}]\label{lem:systole}
$\liminf_n\sys(\tilde d_n)\ge2\pi$.
\end{lemma}

\begin{proof}
Suppose $\sys(\tilde d_n)\le2\pi-\theta$ for some $\theta>0$ and infinitely many $n$. Then $\mathrm{inj}(\tilde d_n)\le\sys(\tilde d_n)/2<\pi$, while conjugate points occur only at distance at least $\pi$ because the curvature is at most $1$. So, by Klingenberg's lemma~\cite[Lemma~5.6]{CE75}, there is a closed geodesic $\gamma_n$ of length $\ell_n=2\,\mathrm{inj}(\tilde d_n)\le2\pi-\theta$ formed by two minimizing geodesics. It is simple, so it bounds two discs; by Gauss--Bonnet each has total curvature $2\pi$ and hence area at least $2\pi$. The loops $\hat\gamma_n(u)=\gamma_n(\ell_nu)$ satisfy $\tilde d_n(\hat\gamma_n(u),\hat\gamma_n(v))=\ell_n|u-v|$ for $|u-v|\le1/2$. Along a subsequence $\ell_n\to\ell$ and $\hat\gamma_n\to\hat\gamma$ uniformly, with $d(\hat\gamma(u),\hat\gamma(v))=\ell|u-v|$ for $|u-v|\le1/2$. If $\ell>0$, the two halves of $\hat\gamma$ are distinct geodesics of length $<\pi$ with common endpoints, which is impossible. So $\hat\gamma$ is constant, equal to some $z$. For small $s$ the closed ball $\overline B_s=\overline B(z,s)$ is convex, hence contractible~\cite[9.27, 9.13]{AKP}, so $S^2\smallsetminus\overline B_s$ is connected by Alexander duality; and $|\overline B_s|_d\to0$ as $s\to0$. For large $n$, $\gamma_n\subset\overline B_s$, so one of its complementary discs lies in $\overline B_s$, and $2\pi\le\limsup_n|\overline B_s|_{\tilde d_n}\le|\overline B_s|_d$, which fails for small $s$.
\end{proof}

Let $R_n=(1+1/n)\max(1,2\pi/\sys(\tilde d_n))$, so that $R_n\to1$, and put $d_n=R_n\tilde d_n$. Then $d_n$ has curvature at most $R_n^{-2}<1$ and $\sys(d_n)>2\pi$; moreover $d_n\to d$ uniformly, $\limsup|A|_{d_n}\le|A|_d$ for closed $A$, and $|S^2|_{d_n}\to|S^2|_d$. By Schlenker's theorem~\cite[Theorem~0.2]{Schlenker06}, \cite{Schlenker96}, there are smooth strictly convex bodies $K_n\subset\Hy^3$ and isometries $\psi_n\colon(K_n^*,\delta_{K_n})\to(S^2,d_n)$. By Theorem~\ref{thm:escape} their diameters are bounded, so after isometries all $K_n$ lie in a fixed ball around $o$, and $\sup_nc(K_n)<1$.

\subsection{Identification of the limit}
Parametrize $K^*$ by $\xi\in S^2$ through
\[
\nu(\xi)=(U(\xi),\xi)/\sqrt{1-U(\xi)^2},
\]
and write $\delta_K(\xi,\xi')$ for $\delta_K(\nu(\xi),\nu(\xi'))$. By~\S\ref{sec:polar}, $\delta_K$ is bi-Lipschitz to the round metric with constants depending only on $c(K)$.

\begin{lemma}\label{lem:H1}
$|K^*|_{\delta_K}=3\int_{\Omega_U}\sqrt{1-|\nabla U|^2}\,d\bar y$, where $\Omega_U=\{\bar y:|\bar y|^2-U(\bar y)^2\le1\}$. If compact convex sets $K_n\to K$ in the Hausdorff sense with $\sup c(K_n)<1$, then $|K_n^*|_{\delta_{K_n}}\to|K^*|_{\delta_K}$.
\end{lemma}

\begin{proof}
In a chart of $S^2$, $\delta_K$ has Kirchheim metric differentials $N_\xi$ almost everywhere. Since the cone distance satisfies $d_C^2=(t-s)^2+2ts(1-\cos\min(\delta,\pi))$, the cone map $(t,\xi)\mapsto t\nu(\xi)$ has metric differential $(\tau,v)\mapsto(\tau^2+t^2N_\xi(v)^2)^{1/2}$ and Jacobian $t^2J(N_\xi)$. Hence the part of the cone at distance at most $1$ from the apex has $\mathcal H^3$-measure $|K^*|_{\delta_K}/3$. At every point of differentiability of $U$ the identity $(\R^3,|\cdot|)\to(\R^3,d_U)$ has metric differential $v\mapsto\sqrt{|v|^2-(\nabla U\cdot v)^2}$, by straight segments and~\cite[Theorem~24.5]{Rockafellar}; Kirchheim's area formula gives the volume formula. For the continuity, $U_n\to U$ locally uniformly and $\nabla U_n\to\nabla U$ at points of differentiability of $U$. Moreover $1_{\Omega_{U_n}}\to1_{\Omega_U}$ almost everywhere, since $|\bar y|^2-U^2$ is $2$-homogeneous and at least $(1-c^2)|\bar y|^2$. Dominated convergence finishes the proof.
\end{proof}

\begin{lemma}\label{lem:H2}
Under the same hypotheses, $\limsup_n\delta_{K_n}\le\delta_K$ uniformly on $S^2\times S^2$.
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:I1}, weak-$*$ upper semicontinuity gives $\limsup_nL_{U_n}(\gamma)\le L_U(\gamma)$ for every Lipschitz $\gamma$, hence $\limsup d_{U_n}\le d_U$, uniformly on compact sets. The unit points $P_n(\xi)=\xi/\sqrt{1-U_n(\xi)^2}$ converge uniformly to $P(\xi)$, and on unit points of a cone $d=2\sin(\min(\delta,\pi)/2)$. If $\delta_K(\xi,\xi')\le\pi-\eta$, then $d_{U_n}(P_n\xi,P_n\xi')<2$ for large $n$, uniformly, so $\delta_{K_n}(\xi,\xi')=2\arcsin(d_{U_n}/2)\le\delta_K(\xi,\xi')+o(1)$. For general pairs, split a $\delta_K$-geodesic into at most $\lceil2\diam(\delta_K)/\pi\rceil+1$ arcs of length at most $\pi/2$ and use the triangle inequality.
\end{proof}

\begin{proposition}\label{prop:H4}
A subsequence of $K_n$ converges in the Hausdorff sense to a compact convex body $K$ with nonempty interior, and $(S^2,d)$ is isometric to $(K^*,\delta_K)$.
\end{proposition}

\begin{proof}
The $\delta_{K_n}$ are uniformly bi-Lipschitz to the round metric. Along a subsequence $K_n\to K$, $\delta_{K_n}\to\delta_\infty$ uniformly, and $\psi_n\to\Phi$ uniformly (by the argument of Lemma~\ref{lem:localiso}). Then $d(\Phi\xi,\Phi\xi')=\lim d_n(\psi_n\xi,\psi_n\xi')=\delta_\infty(\xi,\xi')$, and $\Phi$ is onto as a uniform limit of homeomorphisms of $S^2$; so $(S^2,\delta_\infty)$ is isometric to $(S^2,d)$, and $\delta_\infty$ is a length metric bounded below by a multiple of the round metric. By Lemma~\ref{lem:H2}, $\delta_\infty\le\delta_K$. By the area convergence of Proposition~\ref{prop:smoothing} and $R_n\to1$, and by Lemma~\ref{lem:H1},
\[
|S^2|_{\delta_\infty}=|S^2|_d=\lim_n|S^2|_{d_n}=\lim_n|K_n^*|_{\delta_{K_n}}=|K^*|_{\delta_K}\ge|S^2|_{\delta_\infty},
\]
the last step because the identity $(S^2,\delta_K)\to(S^2,\delta_\infty)$ is $1$-Lipschitz. Since $|\cdot|_{\delta_\infty}\le|\cdot|_{\delta_K}$ on every Borel set and the totals agree, the area measures agree. Lemma~\ref{lem:rigidity}, applied near every point with $\delta=\delta_\infty$ and $\delta'=\delta_K$, gives $\delta_\infty=\delta_K$ locally, hence globally since both are length metrics. Finally, if $K$ had empty interior, then $\sys(\delta_K)=2\pi$ by~\S\ref{sec:lowdim}, contradicting $\sys(d)>2\pi$.
\end{proof}

\begin{proof}[Proof of Theorem A]
Combine the approximation above, Theorem~\ref{thm:escape} and Proposition~\ref{prop:H4}. The dual sphere $K^*$ is a convex spacelike sphere in $\dS^3$ with induced metric $\delta_K$.
\end{proof}

\section{Higher genus: Fuchsian surfaces}\label{sec:genus2}

In this section $S$ is a closed orientable surface of genus $g\ge2$ and $d$ is a length metric on $S$ of curvature at most $1$ in the sense of Alexandrov, with no contractible closed geodesic of length at most $2\pi$. We write $\mathrm{sys}_{\mathrm{ess}}$ for the length of a shortest non-contractible closed curve, $L_0=\mathrm{sys}_{\mathrm{ess}}(d)$, and $\mu_0=L_0/2$.

\begin{theorem}[{smooth case~\cite{LS00}, polyhedral case~\cite{Schlenker01,Fillastre11}}]\label{thm:genus2}
There are a cocompact Fuchsian group $\Gamma\subset\mathrm{Isom}(\Hy^3)$ preserving a plane $P$, and a $\Gamma$-invariant closed convex set $K$ containing $P$ and one of its closed half-spaces, such that the boundary component $\partial^+K$ on the other side of $P$ lies at distance between $\eps>0$ and $H<\infty$ from $P$, and the dual metric of $\partial^+K$ modulo $\Gamma$ is isometric to $(S,d)$. Equivalently, $(S,d)$ is the induced metric of a convex spacelike surface $\Sigma\subset\dS^3$ modulo a cocompact Fuchsian group, and $\Sigma/\Gamma$ embeds in the Lorentzian manifold of constant curvature one $(\{y(p,\delta)\},-d\delta^2+\sinh^2\delta\,h)/\Gamma$.
\end{theorem}

Compactness arguments for Fuchsian groups in related settings appear in~\cite[\S5.2]{Fillastre11}, \cite[Proposition~3.10]{Labeni22}, \cite{FS18} and~\cite[Lemma~3.2]{FIV16}.

\subsection{Coordinates}
Let $P=n^\perp\cap\Hy^3$ with $n\in\dS^3$, and fix a side of $P$. A plane on that side at positive distance $\delta$ from $P$ has a foot point $p\in P$, and its unit normal is $y(p,\delta)=\sinh\delta\, p+\cosh\delta\, n$. So the image of $y$, one of the two components of $\{\langle y,n\rangle>1\}$, is $P\times(0,\infty)$ with the metric $-d\delta^2+\sinh^2\delta\,h$, where $h$ is the hyperbolic metric of $P$.

\begin{lemma}\label{lem:fuchsgraph}
Let $K$ be closed, convex and $\Gamma$-invariant, containing $P$ and the closed half-space on the far side. Assume $K\supset N_\eps(P)$ for some $\eps>0$, and that $\partial^+K\ne\emptyset$ lies in $\{\mathrm{dist}(\cdot,P)\le H\}$. Then:
\begin{enumerate}[label=(\alph*)]
\item Every supporting plane at a point of $\partial^+K$ lies at distance at least $\eps$ from $P$, and the dual surface $\Sigma$ of $\partial^+K$ is the graph $\delta=f(p)$ of the support function $f$ relative to $P$, a $\Gamma$-invariant function with $\eps\le f\le H$. Its maximum and minimum are the maximal and minimal distances of $\partial^+K$ from $P$.
\item The dual length of a curve $p(s)$ in $P$ is $\int\sqrt{\sinh^2 f\,|\dot p|_h^2-((f\circ p)')^2}\,ds\le\int\sinh f\,|\dot p|_h\,ds$.
\item Let $z$ be a point where the supporting plane with foot point $p$ touches $\partial^+K$; it lies at distance $D\le H$ from $P$ and at distance $r$, inside that plane, from the foot of the plane. Then $\sinh D=\sinh f\cosh r$, and $|\nabla f|_h=\sinh f\tanh r$ at points of differentiability. Moreover $f$ is semiconvex, with constants depending only on $\eps$ and $H$, all its Clarke gradients satisfy $|\nabla f|_h\le(1-\eta_1)\sinh f$ with $1-\eta_1=(1-\sinh^2\eps/\sinh^2H)^{1/2}$, and $(\sinh^4\eps/\sinh^2H)\,h\le d_f^2\le\sinh^2H\,h$ as quadratic forms.
\item A closed convex $\Gamma$-invariant set containing $P$ and the closed half-space on the far side, whose boundary meets $P$, equals that half-space.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) follow from the description of planes above; in (a), a supporting plane at a point of $\partial^+K$ bounds a half-space containing $N_\eps(P)$. The identities in (c) are hyperbolic trigonometry in the Lambert quadrilateral spanned by the perpendiculars from $z$ and from the plane to $P$. The function $f$ is the supremum of the support functions $\delta(\cdot,z)$ of the touching points $z$, which have uniform $C^2$ bounds for $D_z\in[\eps,H]$ and bounded $r$; so $f$ is semiconvex. Since $f\ge\eps$ and $D\le H$, the identities give $\tanh^2r=1-\sinh^2f/\sinh^2D\le(1-\eta_1)^2$. So $|\nabla f|_h\le(1-\eta_1)\sinh f$ at points of differentiability, and hence for all Clarke gradients, which are convex combinations of limits of gradients. Finally, by (b), $d_f^2=\sinh^2f\,h-df^2$ lies between $\sinh^2f\,(1-(1-\eta_1)^2)\,h=(\sinh^2f\,\sinh^2\eps/\sinh^2H)\,h$ and $\sinh^2f\,h$, which gives the bounds since $\eps\le f\le H$. For (d), a supporting plane at a point of $\partial K\cap P$ has $P$ on one closed side and contains a point of $P$, so it is $P$.
\end{proof}

\subsection{Approximation and realization}
By Remark~\ref{rem:closedsurf} there are smooth metrics $d_n'$ on $S$ of curvature at most $1$ converging uniformly to $d$, with weak convergence of area measures.

\begin{lemma}\label{lem:esssys}
$\liminf_n\mathrm{sys}_{\mathrm{ess}}(d_n')\ge L_0$. Hence, for large $n$, the universal covering $(\tilde S,\tilde d_n')\to(S,d_n')$ is an isometry on balls of radius $L_0/5$, and the lifted metrics converge uniformly on compact sets.
\end{lemma}

\begin{proof}
Approximate an essential $d_n'$-loop by a $d$-polygon through points at $d_n'$-distance at most $\eps$. Consecutive arcs lie in small contractible balls of $d$, so the polygon is freely homotopic to the loop, and its $d$-length exceeds the $d_n'$-length by $o(1)$. The second statement follows by chaining along geodesics.
\end{proof}

\begin{lemma}\label{lem:contrsys}
Let $\mathrm{sys}_c$ denote the length of a shortest contractible closed geodesic. Then $\liminf_n\mathrm{sys}_c(d_n')\ge2\pi$.
\end{lemma}

\begin{proof}
Contractible closed geodesics of $S$ lift to closed geodesics of $\tilde S$, and conversely. Suppose $\mathrm{sys}_c(d_n')\le2\pi-\theta$ infinitely often. The injectivity radius of $\tilde S$ is attained by cocompactness and is at most $\pi-\theta/2$; the conjugate radius is at least $\pi$. Klingenberg's lemma~\cite[Lemma~5.6]{CE75}, whose proof applies verbatim when the injectivity radius is attained, gives a closed geodesic of length at most $2\pi-\theta$ formed by two minimizing arcs. By Lemma~\ref{lem:esssys}, a subsequence converges to a loop in $(\tilde S,\tilde d)$.
\begin{itemize}[leftmargin=*]
\item If the limit has positive length, every subarc of length at most half its length is minimizing. So it is an isometrically embedded circle, and its projection is a contractible closed geodesic of $d$ of length less than $2\pi$, which is excluded.
\item If the limit is a point, the Jordan curves bound discs in the plane $\tilde S$ of area at least $2\pi$, by Gauss--Bonnet. These discs lie in small convex balls that project injectively, and the area clause gives a contradiction as in Lemma~\ref{lem:systole}.
\end{itemize}
\end{proof}

Put $d_n=R_nd_n'$ with $R_n=(1+1/n)\max(1,2\pi/\mathrm{sys}_c(d_n'))\to1$. Then $d_n$ has curvature less than $1$ and contractible closed geodesics longer than $2\pi$, and the convergence properties persist. By the theorem of Labourie and Schlenker~\cite{LS00}, there are cocompact Fuchsian groups $\Gamma_n$, which we conjugate to preserve $P$, and smooth strictly convex spacelike $\Gamma_n$-invariant surfaces $\Sigma_n\subset\dS^3$ with isometries $\psi_n\colon\Sigma_n/\Gamma_n\to(S,d_n)$. Such a surface is invariant under a cocompact group fixing $n$, so it lies in one of the four components of $\{|\langle y,n\rangle|>1\}$. After replacing $n$ by $-n$ and/or $\Sigma_n$ by $-\Sigma_n$ (the antipodal map commutes with $\Gamma_n$ and preserves the induced metric), it lies in the image of $y$, where it is a graph $\delta=f_n(p)$. At a minimum of $f_n$ the surface $\Sigma_n$ touches the level surface $\delta=\min f_n$ from above, so its second fundamental form with respect to $\partial_\delta$ is at least that of the level surface, which is positive. So $\Sigma_n$ is convex with the orientation of the level surfaces, which are the duals of the equidistant surfaces of $P$. The polar
\[
K_n=\bigcap_{y\in\Sigma_n}\{x:\langle x,y\rangle\le0\}
\]
is a $\Gamma_n$-invariant convex set whose boundary component $\partial^+K_n$ has dual surface $\Sigma_n$. Each half-space contains $P$ and the far side of $P$, since $\langle x,y(p,\delta)\rangle\le-\sinh\delta<0$ there. By Lemma~\ref{lem:fuchsgraph}(d) and compactness of $\Sigma_n/\Gamma_n$, $K_n\supset N_{\eps_n}(P)$ for some $\eps_n>0$, and $\partial^+K_n$ lies within distance $H_n:=\max f_n$ of $P$. Let $h_n$ be the hyperbolic metric of $P/\Gamma_n$.

\begin{lemma}\label{lem:pinchheight}
For large $n$, the intrinsic distance in $\Sigma_n$ from $y$ to $\gamma y$ is at least $\mu_0$ for every $\gamma\in\Gamma_n\smallsetminus\{1\}$ and $y\in\Sigma_n$. If $\gamma$ has translation length $\ell$ for $h_n$, then $f_n\ge\mathrm{arcsinh}(\mu_0/\ell)$ somewhere on the axis of $\gamma$.
\end{lemma}

\begin{proof}
The first statement follows from Lemma~\ref{lem:esssys} for $d_n$. For the second, apply Lemma~\ref{lem:fuchsgraph}(b) to the axis segment from $p$ to $\gamma p$.
\end{proof}

\subsection{Compactness}
\begin{proposition}\label{prop:width}
$\sup_nH_n<\infty$.
\end{proposition}

\begin{proof}
Suppose $H_n\to\infty$, and let $x_n\in\partial^+K_n$ be a point at distance $H_n$ from $P$. Normalize so that $x_n=o=(0,1)$ and $P$ is the hemisphere of radius $e^{H_n}$ centred at $0$, with the far side its exterior. Since $\mathrm{dist}(\cdot,P)-H_n\to-\log t$, every limit of the $K_n$ on compact sets is contained in $\{t\ge1\}$. It is upward closed, because the segments from points of $K_n$ to $P\subset K_n$ converge to upward vertical rays, and $\infty$ is its only ideal point. Every supporting plane of $\partial^+K_n$ is a lower dome, so the lower charts map into $\Sigma_n$. On compact sets of centres the nearest points have height at least $\frac12$ for large $n$. Hypotheses (S) hold with $X=S$, $\Gamma_n$, $\Sigma_n$ and $\sigma_0=L_0/5$, by Lemma~\ref{lem:esssys}. By Lemma~\ref{lem:pinchheight} and maximality of $x_n$, every $\gamma\ne1$ moves $x_n$ by at least $a_0=2\,\mathrm{arcsinh}(\mu_0/2)$. An element of $\Gamma_n$ identifying $\mathrm{ch}_nc$ and $\mathrm{ch}_nc'$, with $c,c'$ in a compact set, maps a touching point in the compact set $Q$ of Lemma~\ref{lem:chart}(a) to a point of $Q$, so it moves $x_n=o$ by at most $2\sup_Qd(o,\cdot)$.

\emph{Case 1: the injectivity radius of $\Hy^3/\Gamma_n$ at $x_n$ tends to infinity.} Hence $\pi_n\circ\mathrm{ch}_n$ is injective on compact sets for large $n$. The limit $G_\infty$ has finite boundary area, bounded by $\mathrm{area}(\partial^+K_n/\Gamma_n)=|S|_{d_n}+4\pi(g-1)$ (Gauss--Bonnet for the third fundamental form), so it satisfies~\ref{G1}--\ref{G3}. Lemmas~\ref{lem:cap} and~\ref{lem:onecap} give a contractible closed geodesic of $d$ of length at most $2\pi$, a contradiction.

\emph{Case 2: the injectivity radius at $x_n$ stays bounded, by $b$ say.} Choose $\beta_n\in\Gamma_n\smallsetminus\{1\}$ moving $x_n$ by at most $2b$, primitive by passing to a root. If $s$ is the distance from the foot point of $x_n$ to the axis, then $\sinh(d(x_n,\beta_nx_n)/2)=\cosh H_n\cosh s\,\sinh(\ell_{\beta_n}/2)$. So $\ell_{\beta_n}\to0$, and $\cosh s\le2\sinh b/\mu_0$ by Lemma~\ref{lem:pinchheight}. Hence the foot point $p_n$ of $x_n$ moves by $o(1)$ under every element of $\Gamma_n$ that moves $x_n$ a bounded distance. By the collar lemma on $P/\Gamma_n$, these elements are powers of $\beta_n$. If $\beta_n^k$ moves $x_n$ by at most $D$, then $|k|\le\sinh(D/2)/\sinh(a_0/2)$, because $\sinh(d(x_n,\beta_n^kx_n)/2)=\cosh H_n\cosh s\,\sinh(|k|\ell_{\beta_n}/2)\ge|k|\sinh(d(x_n,\beta_nx_n)/2)$. Since $|\mathrm{tr}\,\beta_n|=2\cosh(\ell_{\beta_n}/2)\to2$ and $\beta_n$ moves $o$ by at least $a_0$, the normalized $\beta_n$ converge to a parabolic translation $\tau\ne0$, which fixes $\infty$ because the axes of the $\beta_n$ lie in $P$, whose ideal circle tends to $\infty$. The limit $G_\infty$ is $\tau$-invariant. The hypotheses of Lemma~\ref{lem:rankone} hold, with $|X_n|=|S|_{d_n}$ bounded, so $(S,d_n)$ contains essential loops of length less than $\mu_0$, contradicting Lemma~\ref{lem:esssys}.
\end{proof}

By Proposition~\ref{prop:width} and Lemma~\ref{lem:pinchheight}, $\ell_{h_n}(\gamma)\ge\mu_0/\sinh H$ for all $\gamma\ne1$, where $H=\sup_nH_n$. By Mumford's compactness theorem~\cite{Mumford71}, after conjugation in the stabilizer of $P$ and a change of markings, $\Gamma_n\to\Gamma$, and $K_n\to K$ on compact sets. The markings are irrelevant, because $(S,d_n)\to(S,d)$ is a convergence of metric spaces up to homeomorphism.

\begin{lemma}\label{lem:nocollapse}
There is $\eps>0$ with $f_n\ge\eps$ for all large $n$. Hence $\eps\le f\le H$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:fuchsgraph}(d), either $K$ is the half-space together with $P$, or $\partial K\cap P=\emptyset$. In the first case, suppose $f_n(p_n)\ge a>0$ with $p_n$ in a compact set. Then $\cosh r\le\sinh H/\sinh a$ by Lemma~\ref{lem:fuchsgraph}(c), so the touching points stay in a compact set at distance at least $a$ from $P$. Their limit would be a point of $K$ off the half-space, which is impossible. So $f_n\to0$ uniformly on a fundamental domain chosen in a fixed compact set. An essential loop of bounded $h_n$-length then has dual length at most $\sinh(\max f_n)\,L\to0$, contradicting Lemma~\ref{lem:pinchheight}. In the second case $f\ge2\eps>0$ by compactness of $P/\Gamma$, and support functions converge uniformly on compact sets.
\end{proof}

\subsection{Identification of the limit}
\begin{proof}[Proof of Theorem~\ref{thm:genus2}]
By Lemmas~\ref{lem:fuchsgraph}(c) and~\ref{lem:nocollapse}, the dual metrics $d_{f_n}$ are uniformly bi-Lipschitz to $h_n$, and $h_n\to h$. Let $\tilde\varphi_n\colon P\to P$ be equivariant homeomorphisms converging to the identity, as in~\cite[Lemma~3.5]{Labeni22}. Then
\[
|d_{f_n}(\tilde\varphi_nx,\tilde\varphi_ny)-d_{f_n}(x,y)|\le\sinh H\,\bigl(h(\tilde\varphi_nx,x)+h(\tilde\varphi_ny,y)\bigr)\to0.
\]
Arzel\`a--Ascoli gives a subsequence along which the pulled-back metrics on $P/\Gamma$ converge uniformly to a length metric $\delta_\infty$, and $\psi_n\circ\varphi_n$ converges to an isometry $(P/\Gamma,\delta_\infty)\to(S,d)$. Weak-$*$ upper semicontinuity along fixed Lipschitz curves in $P$ (as in Lemma~\ref{lem:usc}(a)) gives $\limsup_nd_{f_n}\le d_f$ on $P$. Choosing $\gamma_0\in\Gamma$ optimal for $d_f$ gives $\delta_\infty\le d_f$ on $P/\Gamma$.

The dual area density is $\sinh f\,\sqrt{\sinh^2f-|\nabla f|^2}\,dA_h$. This is proved as Lemma~\ref{lem:dome}(c): use Kirchheim's metric differential, localize near-minimizers by Lemma~\ref{lem:fuchsgraph}(c), and use Clarke gradients. Since the $f_n$ are uniformly semiconvex by Lemma~\ref{lem:fuchsgraph}(c), $\nabla f_n\to\nabla f$ almost everywhere~\cite[Theorem~24.5]{Rockafellar}. Dominated convergence on Dirichlet domains $F_n\to F$ then gives $|P/\Gamma_n|_{d_{f_n}}\to|P/\Gamma|_{d_f}$. With the weak convergence of areas,
\[
|S|_{\delta_\infty}=|S|_d=\lim_n|S|_{d_n}=\lim_n|P/\Gamma_n|_{d_{f_n}}=|P/\Gamma|_{d_f}\ge|S|_{\delta_\infty},
\]
so the area measures of $\delta_\infty$ and $d_f$ agree. Lemma~\ref{lem:rigidity}, in the form of Remark~\ref{rem:rigidity2}, gives $\delta_\infty=d_f$.
\end{proof}
\section{The torus: cusps}\label{sec:torus}

In this section $d$ is a length metric of curvature at most $1$ on the torus $T^2$, with no contractible closed geodesic of length at most $2\pi$. We put $L_0=\mathrm{sys}_{\mathrm{ess}}(d)$ and $\mu_0=L_0/2$.

\begin{definition}
A \emph{cusp} is a closed convex set $G\subset\Hy^3$ (upper half-space model, cusp point $\infty$) that is invariant under a lattice $\Lambda\subset\R^2$ of horizontal translations, upward closed, and contained in $\{t\ge m\}$ for some $m>0$.
\end{definition}

\begin{lemma}\label{lem:cuspbasics}
Let $G$ be a cusp. Then:
\begin{enumerate}[label=(\alph*)]
\item the vertical projection of $G$ is $\R^2$, and $G$ has nonempty interior;
\item $G/\Lambda\cong T^2\times[0,\infty)$ has finite volume;
\item the supporting planes of $G$ are exactly the lower domes $\partial D(c,\rho_G(c))$, $c\in\R^2$.
\end{enumerate}
Its dual surface $\Sigma_G\subset\dS^3$ is $\Lambda$-invariant, and we call $\Sigma_G/\Lambda=(\R^2,d_{L_G})/\Lambda$ the \emph{Gauss image} of $G/\Lambda$.
\end{lemma}

\begin{proof}
(a) The projection is a convex $\Lambda$-invariant subset of $\R^2$, hence all of $\R^2$; upward closure gives interior points. (b) follows from $G\subset\{t\ge m\}$. (c) A vertical supporting plane would bound the projection. A dome containing $G$ in its half-ball contradicts upward closure. The remaining supporting planes are lower domes, by~\eqref{eq:hull}.
\end{proof}

\begin{theorem}[{polyhedral case~\cite[Theorem~A]{FI11}}]\label{thm:torus}
There are a lattice $\Lambda\subset\R^2$ and a $\Lambda$-invariant cusp $G$ whose Gauss image is isometric to $(T^2,d)$. Equivalently, the universal cover of $(T^2,d)$ is isometric to a convex spacelike surface $\Sigma_G\subset\dS^3$ invariant under a parabolic action of $\Lambda$, and $\Sigma_G/\Lambda$ embeds in the Lorentzian manifold of constant curvature one $(\R^2\times(0,\infty),(|dc|^2-d\rho^2)/\rho^2)/\Lambda$.
\end{theorem}

\begin{lemma}\label{lem:FImatch}
For a convex polyhedral cusp, the Gauss image of~\cite{FI11} coincides with $\Sigma_G/\Lambda$ with its induced length metric.
\end{lemma}

\begin{proof}
In the hyperboloid model the unit normals at a vertex $v$ are the unit vectors of $v^\perp$. So the polygon that~\cite{FI11} attach to $v$ is the set of supporting planes of $G$ through $v$, a spherical polygon in $v^\perp\cap\dS^3$. Parallel transport along an edge $vw$ sends the normal at $v$ of a plane containing $vw$ to the normal at $w$ of the same plane, so the side identifications of~\cite{FI11} are equalities in $\dS^3$. Every supporting plane contains a vertex, so the map is onto $\Sigma_G$. A plane supporting $G$ at two vertices meets $G$ in an edge or face containing both, which the gluing identifies. Hence the glued surface maps homeomorphically onto $\Sigma_G$, with equal lengths.
\end{proof}

\subsection{Polyhedral approximation}
By the construction of Appendix~\ref{app:smoothing} on the torus (Remark~\ref{rem:closedsurf}), the model surfaces $X_n$ of $d$ are spherical cone metrics with all vertex angles at least $2\pi$. Subdividing faces at graph vertices that lie on sides makes them piecewise spherical complexes with finitely many shapes. They converge uniformly to $d$. By Gauss--Bonnet on the torus, $|\omega_{X_n}|(T^2)=|X_n|+\sum_v(\theta_v-2\pi)=2|X_n|$, which is bounded. So input~(d) of Appendix~\ref{app:smoothing} and the Portmanteau theorem give weak convergence of the area measures and the closed-set area clause. As in Lemma~\ref{lem:esssys}, $\liminf_n\mathrm{sys}_{\mathrm{ess}}(X_n)\ge L_0$, and for large $n$ the universal coverings are isometries on balls of radius $L_0/5$.

\begin{lemma}\label{lem:polysys}
For large $n$, $X_n$ has no contractible closed geodesic of length at most $2\pi$.
\end{lemma}

\begin{proof}
Suppose otherwise for infinitely many $n$, and lift such geodesics to the universal covers $\tilde X_n$. If $\tilde X_n$ contains a closed local geodesic of length less than $2\pi$, it contains an isometrically embedded circle of length less than $2\pi$~\cite[Lemma~3.6]{BM10}. Otherwise $\tilde X_n$ is CAT(1)~\cite[II.5.4]{BH}, \cite[Theorem~3.1.2]{Bowditch95}. Then the lifted geodesic has length $2\pi$ and is an isometrically embedded circle, since its arcs of length at most $\pi$ are minimizing~\cite[9.22]{AKP} by continuity. So $\tilde X_n$ contains an isometric circle $C_n$ of length $\ell_n\le2\pi$.

The lifted metrics converge uniformly on compact sets, and isometric circles pass to uniform limits. If $\ell_n\to\ell>0$, the limit is an isometric circle of length at most $2\pi$ in the universal cover of $(T^2,d)$, i.e.\ a contractible closed geodesic of $d$ of length at most $2\pi$, which is excluded. If $\ell_n\to0$, the disc bounded by $C_n$ has area at least $2\pi$ by Gauss--Bonnet (faces of curvature one, cone angles at least $2\pi$ inside, nonpositive turns at boundary cone points). It lies in a small convex ball, which contradicts the area clause as in Lemma~\ref{lem:systole}.
\end{proof}

By~\cite[Theorem~A]{FI11} and Lemma~\ref{lem:FImatch}, there are convex polyhedral cusps $G_n$ with lattices $\Lambda_n$, and isometries $\psi_n$ from their Gauss images onto $X_n$. Normalize by a scaling and a horizontal translation, which are isometries fixing $\infty$, so that the minimal height of $G_n$ is $1$, attained over $0$. Hypotheses~(S) of \S\ref{sec:general} then hold with $X=T^2$, $\Gamma_n=\Lambda_n$, $\Sigma_n=\Sigma_{G_n}$ and $\sigma_0=L_0/5$. Here the metrics $d_n$ of (S) are the pulled-back metrics $\bar d_n$ of Appendix~\ref{app:smoothing}, and the quotient $\Sigma_{G_n}/\Lambda_n$ of (S) is identified with the model surface $X_n$ by $\psi_n$; we use the name $X_n$ for both.

\subsection{Compactness}
\begin{lemma}\label{lem:latticesys}
For large $n$, $\mathrm{sys}_{\mathrm{ess}}(X_n)\ge\mu_0$, and every $\tau\in\Lambda_n\smallsetminus\{0\}$ satisfies $|\tau|\ge\mu_0$.
\end{lemma}

\begin{proof}
The first statement was noted above. The chart path $s\mapsto s\tau$ has dual length at most $|\tau|$, since $\rho_{G_n}\ge1$, and it closes up to an essential loop of $X_n$.
\end{proof}

\begin{proposition}\label{prop:latticebound}
After passing to a subsequence, $\Lambda_n\to\Lambda$, a lattice, and the heights of the lower boundaries of the $G_n$ are bounded.
\end{proposition}

\begin{proof}
Let $\tau_n^1,\tau_n^2$ be reduced bases with $\mu_0\le|\tau_n^1|\le|\tau_n^2|$. If both are bounded, a subsequence converges to a lattice. Moreover $G_n$ contains the convex hull of $\infty$ and the $\Lambda_n$-orbit of $(0,1)$, whose lower boundary has height bounded in terms of the diameter of a fundamental domain. It remains to exclude two cases.

\emph{Case $|\tau_n^1|\to\infty$.} For every compact $C$, all nonzero lattice translates of $C$ are disjoint from $C$ for large $n$, so $\pi_n\circ\mathrm{ch}_n$ is injective on $C$. The normalized limit $G_\infty$ is upward closed, contained in $\{t\ge1\}$, and has $\infty$ as its only ideal point, since lattice translates escape horizontally. Its boundary area is finite: balls around $(0,1)$ embed in the quotients, and $\mathrm{area}(\partial G_n/\Lambda_n)=|X_n|$ by Gauss--Bonnet on the torus. So $G_\infty$ satisfies~\ref{G1}--\ref{G3}, and Lemmas~\ref{lem:cap} and~\ref{lem:onecap} give a contractible closed geodesic of $d$ of length at most $2\pi$, a contradiction.

\emph{Case $|\tau_n^1|$ bounded and $|\tau_n^2|\to\infty$.} Along a subsequence $\tau_n^1\to\tau\ne0$. The limit $G_\infty$ is $\tau$-invariant, upward closed, contained in $\{t\ge1\}$, and has $\infty$ as its only ideal point. For a compact $C$, the elements of $\Lambda_n$ of length at most $\mathrm{diam}\,C$ are multiples $k\tau_n^1$ with $|k|\le\mathrm{diam}\,C/\mu_0$, for large $n$. So Lemma~\ref{lem:rankone} applies with $\beta_n=\tau_n^1$. It gives essential loops of $X_n$ of length less than $\mu_0$, contradicting Lemma~\ref{lem:latticesys}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:torus}]
By Proposition~\ref{prop:latticebound}, a subsequence of the $G_n$ converges on compact sets to a $\Lambda$-invariant cusp $G$ with heights in $[1,H']$, where $H'$ bounds the lower boundaries. Since $1\le\rho_{G_n}\le H'$, Lemma~\ref{lem:dome}(b) gives $|\nabla\rho_{G_n}|^2\le1-H'^{-2}$. So the chart metrics satisfy $|dc|/H'^2\le ds\le|dc|$. Let $A_n\in GL_2(\R)$ with $A_n\Lambda=\Lambda_n$ and $A_n\to I$. By Arzel\`a--Ascoli, the metrics $A_n^*d_{L_{G_n}}$ on $\R^2/\Lambda$ converge to a length metric $\delta_\infty$, and $\psi_n\circ A_n$ converges to an isometry onto $(T^2,d)$. Lemma~\ref{lem:usc}(a) gives $\delta_\infty\le d_{L_G}$. Chart areas converge by Lemma~\ref{lem:usc}(b), after the change of variables by $A_n$ (with $|\det A_n|\to1$). Together with the weak convergence of areas, this shows that the area measures of $\delta_\infty$ and $d_{L_G}$ agree. Finally Lemma~\ref{lem:rigidity}, in the form of Remark~\ref{rem:rigidity2}, gives $\delta_\infty=d_{L_G}$.
\end{proof}

\section{Asymptotic cones}\label{sec:application}

\begin{corollary}[Corollary D]\label{cor:D}
Let $S=(S^2,d)$ be CAT(1) with $\sys(d)>2\pi$, let $K$ be given by Theorem~A, and let $U_1=U*\rho_1$ with $U=h_{\hat K}$. Then $M=(\R^3,d_{U_1})$ is a Hadamard $3$-manifold, isometric to a smooth convex spacelike hypersurface of Minkowski space, and its asymptotic cone is $C(S)$.
\end{corollary}

\begin{proof}
$M$ is a Hadamard manifold by the proof of Lemma~\ref{lem:I1}. Since $U$ is $1$-homogeneous, $x\mapsto x/t$ is an isometry from $(\R^3,d_{U_1}/t)$ onto $(\R^3,d_{U_t})$, where $U_t=U*\rho_{1/t}$. As shown in that proof, $d_{U_t}\to d_U$ uniformly on compact sets, and $(\R^3,d_U)=C(K^*,\delta_K)\cong C(S)$.
\end{proof}

Let $\delta_{\mathrm{IN}}$ denote the Izeki--Nayatani invariant. It vanishes for Hadamard manifolds~\cite{IN05}, and $\delta_{\mathrm{IN}}(Y_\omega)\le\lim_\omega\delta_{\mathrm{IN}}(Y_i)$ for ultralimits~\cite[Proposition~4.2]{IKN09}. Combined with these facts, Corollary~D gives $\delta_{\mathrm{IN}}(C(S))=0$ for such $S$ without a limiting argument over metrics. A CAT(1) sphere $S$ with $\sys=2\pi$ is the limit of $\lambda S$ as $\lambda\downarrow1$, and $\lambda S$ satisfies the hypothesis of Corollary~D, so $C(S)$ is the limit of the cones $C(\lambda S)$, and the ultralimit inequality gives $\delta_{\mathrm{IN}}(C(S))=0$ as well.

\appendix
\section{Smooth approximation with control of area}\label{app:smoothing}

The following is the form of~\cite[Theorem~1.4]{CHRT25} that we use. In arXiv version~3 of~\cite{CHRT25}, the area clause of Theorem~1.4 is stated with equality for compact sets and without proof; weak convergence of area measures gives the inequality for closed sets. The text of~\cite{CHRT25} also does not check that every vertex of the polyhedral approximants has total angle at least $2\pi$, a condition on which the curvature bound depends. We prove the inequality we need for CAT(1) spheres, together with that condition, following the construction of~\cite[\S7]{CHRT25}.

\begin{proposition}\label{prop:smoothing}
Let $(S^2,d)$ be a CAT(1) sphere. There are Riemannian metrics $d_n$ on $S^2$, smooth for smooth structures diffeomorphic to the standard one, with curvature at most $1$, such that $d_n\to d$ uniformly, $|S^2|_{d_n}\to|S^2|_d$, and $\limsup_n|A|_{d_n}\le|A|_d$ for every closed $A\subset S^2$. Here $|\cdot|$ is the two-dimensional Hausdorff measure.
\end{proposition}

\begin{remark}\label{rem:closedsurf}
The proof below uses the sphere only through the existence of triangulations, which hold on any length surface~\cite[Theorem~1.2]{CR22}, \cite[Proposition~5.2]{NR23}, and through Gauss--Bonnet. Hence Proposition~\ref{prop:smoothing} and Corollary~\ref{cor:omegaplus} hold for metrics of curvature at most $1$ on any closed surface $S$, with $|\omega_n|(S)\le2|S|_{d_n}-2\pi\chi(S)$; the vertex-angle lemmas use triangles of diameter below a uniform local CAT(1) radius.
\end{remark}

\begin{corollary}\label{cor:omegaplus}
The curvature measure of a CAT(1) sphere satisfies $\omega^+\le\Haus$. Since curvature and area are local, the same holds for every metric locally isometric to open subsets of a CAT(1) sphere.
\end{corollary}

\subsection{Inputs}
We use the following facts about the theory of~\cite{AZ62}. Page numbers refer to the Russian edition.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item \emph{Sector angles} \cite[Ch.~IV, \S4]{AZ62}. Sector angles are additive (Theorem~5), and the total angle $\theta(v)$ at a point is the sum of the angles of the sectors of any partition of a neighbourhood. For a convex sector (Ch.~II, n.~13, p.~36) of angle $s$, the angle between its bounding shortest arcs is $\min(s,\pi)$; and the two sectors determined by a shortest arc through $v$ have angle at least $\pi$ (Theorem~6, p.~96).
\item \emph{Turns} \cite[Ch.~VI]{AZ62}. The turn of a shortest arc is nonpositive from each side (Theorem~6, p.~159). For a simple arc $L$, the sum of its two turns equals the curvature of $L$ minus its endpoints (Theorem~3, pp.~150--151).
\item \emph{Area of a normal triangle} \cite[Ch.~VIII, Lemma~4 and Theorem~2, pp.~209--210]{AZ62}. Let $T$ be a disc-homeomorphic normal triangle, in the sense that no curve in $T$ between two vertices is shorter than the side (Ch.~VI, n.~15, p.~171). Let $d(T)$ be its inner diameter and $T^\circ$ the Euclidean triangle with the same side lengths. Then
\[
\mathrm{area}(T^\circ)\le\sigma_0(T)+c\,\bar\omega^-(T)\,d(T)^2 ,
\]
with an absolute constant $c$. Here $\bar\omega^-(T)=\omega^-(\mathring T)+\sum_i\tau_i^-$ is the negative curvature of the interior plus the negative parts of the turns of the open sides towards $T$ (Ch.~VI, p.~175). Moreover $\sigma_0(T)\le\sigma(T)$ by the definition of area (Ch.~VIII, (9)); area is a measure (Theorem~4), shortest arcs have zero area (Theorem~5), and area agrees with Hausdorff measure (p.~214).
\item \emph{Convergence} \cite[Ch.~VIII, Theorem~9, p.~216; Ch.~VII, Theorem~6 with Remark~1, p.~192]{AZ62}. Suppose metrics on a fixed compact surface define the same topology, converge uniformly, and have uniformly bounded absolute curvature. Then their area measures and their curvature measures converge weakly to those of the limit.
\item \emph{Triangulations} \cite[\S2.2]{CHRT25}, based on~\cite[Theorem~1.2]{CR22} and~\cite[Proposition~5.2]{NR23}. For every $\eps\in(0,\pi/8)$ the sphere $(S^2,d)$ has a triangulation by convex Jordan geodesic triangles of diameter at most $\eps$, not necessarily edge to edge, whose edge graph with its induced length metric is $\eps$-isometric to $(S^2,d)$.
\item \emph{Smoothing of cone points} \cite[Lemma~7.1]{CHRT25}. At a cone point of angle $2\pi\alpha$, $\alpha>1$, of a polyhedral surface with faces of curvature $1$, the conformal factor $\lambda$ can be modified on a Euclidean disc $B(0,\delta)$ to a smooth $\lambda_\delta$ with curvature at most $1$ and $\lambda\le\lambda_\delta\le\lambda(\delta)$.
\end{enumerate}

\subsection{Angles}
\begin{lemma}\label{lem:A0}
$\theta(v)\ge2\pi$ for every $v\in S^2$.
\end{lemma}

\begin{proof}
Geodesics in a CAT(1) surface extend locally~\cite[II.5.12]{BH}, so $v$ is an interior point of a geodesic. By~(a) the two sectors it determines have angle at least $\pi$.
\end{proof}

\begin{lemma}\label{lem:A1}
Let $T$ be a convex Jordan geodesic triangle with $\diam T<\pi/8$, with vertex $v$ and adjacent vertices $x,y$, and let $s$ be the sector angle of $T$ at $v$. Then $s<\pi$, $s$ equals the Alexandrov angle $\angle_v(x,y)$, and the angle at $v$ of the spherical triangle with the same side lengths is at least $s$.
\end{lemma}

\begin{proof}
Since $T$ is convex, points of $T$ near $v$ are joined by shortest arcs in $T\cap U$ for a small neighbourhood $U$ of $v$, so the sector of $T$ at $v$ is convex and $\angle_v(x,y)=\min(s,\pi)$ by~(a). If $s\ge\pi$, the comparison angle at $v$ is at least $\pi$, so $d(x,y)=d(x,v)+d(v,y)$ and $[x,v]\cup[v,y]$ is a geodesic of length $<\pi$, hence equal to $[x,y]$; then $\partial T$ is not a Jordan curve. So $s<\pi$, $\angle_v(x,y)=s$, and the last claim is angle comparison.
\end{proof}

\begin{lemma}\label{lem:A2}
For a triangulation as in~(e), $\sum_T\bar\omega^-(T)\le\omega^-(S^2)$.
\end{lemma}

\begin{proof}
Divide the sides of the faces into open edges of the edge graph and graph vertices lying in the interiors of sides; the turn of a side is the sum of the turns of these pieces~\cite[Ch.~VI, Theorem~4, (19), p.~151]{AZ62}, which applies since $\theta(w)\ne0$ by Lemma~\ref{lem:A0}. Each open edge of the edge graph lies in the interior of exactly two face sides, one on each side of it, so its two turns in~(b) are the contributions of these two faces. For an open edge $e$, (b) gives $|\tau_l(e)|+|\tau_r(e)|=-\omega(e)\le\omega^-(e)$. At a graph vertex $w$ in the interior of the sides of $k$ faces, the turn of the side of such a face $T$ at $w$ is $\pi-\varphi_T(w)\le0$, where $\varphi_T(w)$ is the sector angle of $T$ at $w$. The sum of the $\varphi_T(w)-\pi$ is at most $\theta(w)-2\pi=-\omega(\{w\})\le\omega^-(\{w\})$: for $k\ge2$ because $\sum_T\varphi_T(w)\le\theta(w)$, and for $k=1$ because the complementary sector has angle at least $\pi$ by~(a). Interiors of faces, open edges and these vertices are disjoint.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:smoothing}}
Let $\eps_n\downarrow0$ with $\eps_n<\pi/8$ and let $\mathcal T_n$ be triangulations as in~(e).

\emph{Model surfaces.} Each face $T$ has sides shorter than $\pi/8$ and satisfies the strict triangle inequalities, since a vertex on the geodesic between the other two would contradict uniqueness of geodesics and the Jordan property. Let $\tilde T$ be the spherical triangle with the same side lengths. Gluing the $\tilde T$ by arc length along the edge graph gives a polyhedral surface $X_n$ with curvature $1$ away from the graph vertices, and a homeomorphism $h_n\colon S^2\to X_n$ that is the identity on the edge graph.

Let $v$ be a graph vertex lying in the interior of the sides of $k$ faces. Each such face contributes $\pi$ to the angle of $X_n$ at $v$.
\begin{itemize}[leftmargin=*]
\item If $k\ge2$, the angle is at least $2\pi$.
\item If $k=1$, the faces having $v$ as a vertex fill the complementary sector of a geodesic through $v$, of angle at least $\pi$. By~(a) and Lemma~\ref{lem:A1} their model angles add up to at least $\pi$.
\item If $k=0$, Lemmas~\ref{lem:A1} and~\ref{lem:A0} give $\sum_T\tilde\alpha_T(v)\ge\sum_Ts_T(v)=\theta(v)\ge2\pi$.
\end{itemize}
Thus every graph vertex of $X_n$ is either a smooth point of angle $2\pi$ or a cone point of angle $2\pi\alpha$ with $\alpha>1$; along open edges the metric is smooth. Let $\bar d_n$ be the pulled-back metric. For $x,y$ in the boundary of one face, $d(x,y)\le d_{\tilde T}(\tilde x,\tilde y)$ by the CAT(1) inequality. Replacing the pieces of a $\bar d_n$-near-geodesic inside each face by $d$-geodesics gives $d\le\bar d_n+3\eps_n$, and the $\eps_n$-isometric edge graph gives $\bar d_n\le d+5\eps_n$, as in the proof of~\cite[\S6, Theorem~1.2]{CHRT25}.

\emph{Area.} For a spherical triangle with sides at most $\eps$, area $E$ and Euclidean comparison area $A$, L'Huilier's and Heron's formulas give $E\le4\tan(E/4)=A\prod_i\sqrt{\tan(z_i/2)/(z_i/2)}$ with $z_i\in[0,3\eps/2]$. Hence $E\le(1+C\eps^2)A$ with an absolute constant $C$, uniformly even for nearly degenerate triangles. A convex Jordan geodesic triangle is normal and its inner diameter is its diameter, so~(c) and Lemma~\ref{lem:A2} give
\[
|X_n|=\sum_T|\tilde T|\le(1+C\eps_n^2)\Bigl(\sum_T\sigma(T)+c\,\eps_n^2\sum_T\bar\omega^-(T)\Bigr)\le(1+C\eps_n^2)\bigl(|S^2|_d+c\,\omega^-(S^2)\,\eps_n^2\bigr),
\]
using that faces do not overlap and shortest arcs have zero area.

\emph{Smoothing.} At each cone point choose disjoint conformal discs $B(0,\delta_i)$ and apply~(f). Since $\lambda_\delta\le\lambda(\delta)$, each modified disc has area at most $\lambda(\delta_i)\pi\delta_i^2$; choose the $\delta_i$ so that these areas and the diameters of the discs have sums at most $\eps_n$. The resulting smooth metric $Y_n$ has curvature at most $1$, the identity outside the discs is a $2\eps_n$-isometry, and $|Y_n|\le|X_n|+\eps_n$. Let $d_n$ be its pull-back to $S^2$. Then $d_n\to d$ uniformly and $\limsup_n|S^2|_{d_n}\le|S^2|_d$.

\emph{Weak convergence.} Since the curvature $k_n$ of $d_n$ is at most $1$, $|\omega_n|(S^2)=2\int k_n^+\,dA_n-4\pi\le2|S^2|_{d_n}-4\pi$, which is bounded. By~(d) the area measures converge weakly to $\Haus_d$, and the Portmanteau theorem~\cite[Theorem~2.1]{Billingsley} gives $\limsup_n|A|_{d_n}\le|A|_d$ for closed $A$ and $|S^2|_{d_n}\to|S^2|_d$. \qed

\begin{proof}[Proof of Corollary~\ref{cor:omegaplus}]
By~(d), $k_n\,dA_n\to\omega$ weakly. Along a subsequence $\omega_n^+\to\mu$ and $\omega_n^-\to\nu$ weakly, so $\omega=\mu-\nu$, and $\omega^+\le\mu$ by minimality of the Jordan decomposition. As $\omega_n^+\le dA_n$, the proposition gives $\mu\le\Haus_d$.
\end{proof}

\begin{remark}
Corollary~\ref{cor:omegaplus} can also be deduced from the excess inequality $\delta(T)\le|T|$ of~\cite[Theorem~1.2]{CHRT25}, using Lemma~\ref{lem:A1} to identify the angles of small convex triangles with their sector angles.
\end{remark}

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}